\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\W}{\mathcal W_2}\newcommand{\T}{\mathcal T_2}
\newcommand{\R}{\mathbb R}\newcommand{\Q}{\mathbb Q}
\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\xor}{\mathbin\oplus}
\DeclareMathOperator{\dist}{dist}
\title{Sharp approximation and capacity of ternary Boolean costs\\[4pt]\large Two independent stars, nonnegative costs, and unequal tolerances}
\author{Robert Barritz\\\small Prepared with substantive AI assistance}
\date{Manuscript, edition 4, 20 October 2026\\[-2pt]\small DOI: \href{https://doi.org/10.5281/zenodo.23522843}{10.5281/zenodo.23522843}}
\begin{document}
\maketitle
\begin{abstract}
We study the error incurred when a nonnegative ternary Boolean cost,
realizable by a network of treewidth at most two, is approximated by the
sum of two independent hidden-variable stars. Costs are retained absolutely,
including their constant part. We give an exact weighted maximum-norm
distance formula and attained cost bounds. In the uniform norm the sharp
bounds are one fifth of the largest entry and one thirty-first of the total;
we describe their equality cases and the exact effect of a common lower
floor. For eight independently positive tolerance scales, the least total
and least peak needed for unit error have explicit finite min--max formulas.
The peak formula admits an analytical construction using four aggregate
parameters, replacing a previous thirty-vertex interpolation. We also give
the total-cost law with eight tolerance scales and a lower floor. When the
scales are constant on each cube parity, joint total and peak budgets have
at most two Pareto-minimal cost pairs. The arguments use clipping at zero,
an elementary weighted-box construction, and the root-capacity criterion
from the companion compression paper.
\end{abstract}

\noindent\textbf{Status and human assessment.}
These are AI-assisted candidate theorems, supported by written arguments
and exact software checks; they have not met AIM-R's established-status
threshold. No human mathematician has examined this work. The author's
non-specialist reading of the project is not mathematical validation.
The separate fresh-context exposition assessment is recorded in the support.
No proof-assistant formalization is supplied. The accompanying
\emph{Verification and Reproducibility Report} records the scope of earlier
component reviews and the checks of this edition.

\section{Introduction and conventions}

\subsection{The approximation question}
A network of Boolean variables with unary and pair costs defines a cost on
its boundary: fix the visible variables and minimize over the hidden ones.
Exact compression asks how small a network can preserve every boundary cost.
Approximate compression asks how much error is necessary when we insist on
an even smaller representation. This paper addresses the latter question
for three boundary variables.

The companion paper \cite{compression} proves that three hidden bits and
nine pair scopes suffice at ordinary treewidth two. A smaller class is the
sum of two independent three-arm stars: the two hidden bits have no edge
between them, and each interacts separately with each boundary bit.
Within width two this is the response class available with at most two
hidden bits, or at most eight genuine pair scopes. We denote it by $\T$.
This resource interpretation uses the companion obstruction theorem; it
is not an assertion about arbitrary networks without a width restriction.

The question is quantitative: given a width-two response $F$, how far is it
from $\T$, and how much observable cost is required for that error to be large?
The answer depends on the nonnegative baseline. For example,
\[
 C=(1,5,7,7,0,1,3,7),\qquad U=(3,5,5,3,5,3,3,5)
 \tag{\textsc{examples}}\label{ex:two}
\]
both have best uniform error one. But $C$ has total $31$ and peak $7$,
whereas $U$ has total $32$ and peak $5$. Thus the cheapest table in total
and the cheapest table in peak are different. Their zeros and unequal face
costs explain why clipping matters.

\subsection{Model, indexing, and parameters}
All primitive costs are finite nonnegative rationals unless the real-cost
extension is explicitly invoked. Nullary, unary and binary factors are
allowed. A response is
\[
 F(x)=\min_{y\in\{0,1\}^h}\sum_e \theta_e((x,y)|_e),
 \qquad x\in\{0,1\}^3.
\]
An occupied variable pair is \emph{genuine} if its combined binary table
has nonzero mixed difference, and hence cannot be absorbed into unary
costs and a constant. The interaction graph has one edge for each such
pair. Its \emph{ordinary treewidth} is at most two: it has a tree of bags
of at most three vertices, every edge has both ends in some bag, and the
bags containing each vertex form a connected subtree. Let $\W$ be this response class.
The definition of $\T$ is the literal two-star class just described, with
nonnegative factors and the same absolute-cost convention. Multiple factors
on one scope may be combined. Constants are retained, rather than quotiented
out or freely subtracted.

We write $z_+=\max(z,0)$. Table entries are in lexicographic order $000,001,\ldots,111$, identified
with integers $0,\ldots,7$. The complementary parity indexing is
\[
 e=(0,3,5,6),\qquad o=(7,4,2,1),\qquad o_i=e_i\xor7.
\]
Here $\xor$ denotes bitwise exclusive-or. The names $a_i=F(e_i)$ and
$b_i=F(o_i)$ will denote costs. We orient a strictly switching table so
that $a$ is its cheaper parity bank, and write $E=\sum a_i$, $O=\sum b_i$.

For $\tau\in\Q_{>0}^8$, set
\[
 \|f\|_\tau=\max_x\frac{|f(x)|}{\tau_x},\qquad
 \Gamma_\tau(F)=\inf_{G\in\T}\|F-G\|_\tau.
\]
Larger tolerance scales allow more absolute error. In contrast, the
observable total $S(F)=\sum_xF(x)$ and peak $M(F)=\max_xF(x)$ are unweighted.
We suppress $\tau$ when all scales equal one. The capacities
\[
 L_S(\tau)=\min_{F\in\W,\,\Gamma_\tau(F)\ge1}S(F),\qquad
 L_M(\tau)=\min_{F\in\W,\,\Gamma_\tau(F)\ge1}M(F)
 \label{eq:capacities}\tag{1}
\]
are minimum costs needed to sustain unit approximation error. Attainment
and equality of the attained gap to one are part of the results, not part
of this notation. For $g,c\in\Q_{\ge0}$ we also study
\[
 \Phi_\tau(g,c)=\min\{S(F):F\in\W,\ \Gamma_\tau(F)=g,\ F(x)\ge c\ \forall x\}.
 \tag{2}\label{eq:floorproblem}
\]
The floor is a lower bound. We separately prove that an optimum can have
minimum entry exactly $c$. These conventions prevent confusing a floor
constraint with adding a constant to one fixed table.

\paragraph{A notation guide.}
The following symbols retain their meanings throughout the paper.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Symbols & Meaning\\\midrule
$\tau_x$, $g$, $c$ & positive tolerance scale, target error, lower floor\\
$a_i,b_i$; $E,O$ & complementary low/high costs; their parity totals\\
$P,X_i,T,U_i$ & canonical cost entries at a chosen low root\\
$S(F),M(F)$ & total and largest observable cost\\
$A_i,B_i$ & tolerance scales at the corresponding low/high indices\\
$L_S,L_M$, $\Phi_\tau$ & unit-error capacities; total with a floor\\\bottomrule
\end{tabular}
\end{center}
Proof auxiliaries are introduced locally and given distinguishing
superscripts or subscripts. In particular tolerance scales are never
cost entries. Section~\ref{sec:peak} begins with the explicit conversion
from its local entry names to $P,X_i,T,U_i$; Section~\ref{sec:floor}
resets its longer allocation notation before stating the formula.

\subsection{Results and proof roadmap}
Our principal statements have stable identifiers in the support record.
\begin{itemize}
\item \textbf{ACAP-01:} an exact weighted distance and a nearest-table
construction, obtained by intersecting a weighted box with six polyhedral
regions (Section~\ref{sec:distance}).
\item \textbf{ACAP-02:} the sharp uniform constants $1/5$ and $1/31$,
all equality tables, and the three-piece floor law
(Section~\ref{sec:uniform}).
\item \textbf{ACAP-03:} closed formulas for arbitrary-eight-scale total
and peak capacities (Section~\ref{sec:weighted}); the new four-parameter
peak proof is \textbf{ACAP-04} (Section~\ref{sec:peak}).
\item \textbf{ACAP-05:} the arbitrary-eight-scale floor law
(Section~\ref{sec:floor}).
\item \textbf{ACAP-06:} the parity-tolerance joint budget theorem and its
inverse (Section~\ref{sec:joint}).
\end{itemize}
The graph-theoretic premise is the companion root-capacity criterion.
We first explain how it describes the response domain. A box-intersection
argument then computes the exact distance. Positive error leaves at most
one expensive-parity cost below its tolerance threshold. This separates
the capacity problem into a fully unclipped case and four possible clipped
cases. The total follows from a three-variable allocation problem. For
the peak, seven tolerance coordinates reduce to four aggregate parameters;
one interval choice and one split of a total produce an extremizer.

No graph census or stored optimization-certificate catalogue is a premise
of these capacity proofs. Exact checks in the support test the printed
identities and implementations. They do not replace the arguments below.

\subsection{Relation to earlier work}
Pointwise minimization over auxiliary bits is standard in quadratization
\cite{boros}; nonnegative valued-constraint expressibility has an established
algebraic theory \cite{cohen}. Neither operation is introduced here.
Signed independent-star energies are, after negation and an appropriate
constant quotient, tropical restricted Boltzmann models \cite{cueto}.
The six same-sign conditional-face regions appear in Seigal and
Mont\'ufar's description of a small Boltzmann model
\cite[Theorem~1.1 and Section~2.1]{seigal}. Sums of differently oriented
supermodular cones have a general facet description
\cite[Theorem~8]{sonthalia}. These precedents are especially relevant to
the geometry underlying our two-star class.

Our quantitative question retains nonnegative primitive costs and absolute
baselines, uses a weighted maximum norm, and restricts the source to
ordinary width two. The probabilistic approximation bounds of
Mont\'ufar and Morton \cite[Theorem~13]{montufar}, and the approximation
bounds of Mont\'ufar, Rauh and Ay \cite[Theorem~5.1]{montufar-rauh-ay},
use Kullback--Leibler divergence. Such bounds do not transfer to our metric without an additional
argument. The proposed contributions here are the attained absolute-cost
laws, their clipping and floor dependence, and their constructions.
We claim no new general cone-sum principle or six-region geometry.
The accompanying novelty audit compares the exact models and theorems;
it is a bounded primary-source search, not a certification of historical priority.

\tableofcontents
\section{The response domain and exact weighted distance}\label{sec:distance}

\subsection{What is imported from the compression theorem}
Call a nonnegative table a \emph{majority table} if
\[
 F(x)\le\sum_{y:\,|x-y|_1=1}F(y)\qquad(x\in\{0,1\}^3).
 \tag{3}\label{eq:majority}
\]
For a fixed pair of visible variables, its conditional mixed difference
is $F_{00z}+F_{11z}-F_{01z}-F_{10z}$, for $z=0,1$, after putting that
pair first. The pair is \emph{nonswitching} when the product of these
two differences is nonnegative. Zeros are included. Otherwise it switches
strictly. If all three pairs switch strictly, the six faces have one
consistent cheaper parity: the sum of the two opposite parity gaps is
always $O-E$, so their common signs agree across pairs.

Here are the exact companion premises. Lemma~12.2 of
\cite{compression} gives the majority inequalities. Lemma~12.3 gives a
two-star realization for every nonswitching majority table; Theorem~13.1
and Lemma~13.3 exclude strict switching in a two-star response. Thus those
nonswitching majority tables are exactly $\T$. Theorem~12.13 of that
paper gives its table-only recognition and synthesis criterion: a strictly
switching majority table is in $\W$ exactly when one cheaper-parity
index $r$ satisfies
\[
 \sum_{i\ne r}\max(0,b_i-a_r,b_r-a_i)\le E-2a_r.
 \tag{4}\label{eq:root}
\]
In the companion notation its scalar is
\[
 \kappa_r(F)=\sum_{i\ne r}\max(0,b_i-a_r,b_r-a_i)-(E-2a_r),
\]
so $\kappa_r(F)\le0$ is exactly \eqref{eq:root}.
Lemma~12.12 of \cite{compression} supplies the constructive nonnegative
Sun realization and covers weak cheaper-face inequalities as well. A Sun has
three hidden vertices forming a triangle; each visible vertex is joined
to two of them. These are graph and synthesis premises of this paper;
we do not infer them from the calculations of capacities.

There is a useful direct consequence of \eqref{eq:root}. Write $H=O-E$.
Selecting $b_i-a_r$ in all three maxima gives $H\le a_r+b_r$.
For $j\ne r$, select $b_r-a_j$ in row $j$ and $b_i-a_r$ in the other
two rows. The same comparison gives $H\le a_j+b_j$. Hence
\[
 H\le a_j+b_j\quad\hbox{for every }j,\qquad 3H\le2E.
 \tag{5}\label{eq:guards}
\]
The selections are legitimate even if a selected expression is negative.
In particular $E\le O\le 2E$ in the cheaper-even orientation.

For later use choose the root $0$ and write
\[
 F=(P,U_3,U_2,X_1,U_1,X_2,X_3,T),\quad X=\sum_{i=1}^3X_i.
\]
Then \eqref{eq:root} is
\[
 X-P\ge\sum_{i=1}^3\max(0,U_i-P,T-X_i).
 \tag{6}\label{eq:canonicalroot}
\]
Nonnegativity, the eight majority inequalities, $O\ge E$, and
\eqref{eq:canonicalroot} define the canonical closed cone $Q$.
Adding $O\le2E$ and $E\le2O$ changes nothing, by \eqref{eq:guards}.
There are eight indexed images of $Q$ under visible exclusive-or. Together
with $\T$ they cover $\W$: a nonswitching table belongs to $\T$; a strict
table has an admitted root, which can be sent to $0$. Conversely a point
in $Q$ is either nonswitching or satisfies the Sun sufficiency criterion.
This deduction states explicitly the interface with the companion theorem.

\subsection{A weighted box intersects a nonswitching region}
For this box lemma use indexed lexicographic coordinates $(f_0,f_1,f_2,f_3,f_4,f_5,f_6,f_7)$ and the cone $\mathcal K$
defined by nonnegativity and
\[
 \begin{split}
 f_0+f_6&\le f_2+f_4,\qquad f_1+f_7\le f_3+f_5,\\
 f_2&\le f_0+f_3+f_6,\quad f_4\le f_0+f_5+f_6,\\
 f_3&\le f_1+f_2+f_7,\quad f_5\le f_1+f_4+f_7.
 \end{split}\tag{7}\label{eq:K}
\]
This is the majority domain with both conditional differences on the
first visible pair nonpositive. The four omitted majority inequalities
follow from the two face inequalities and nonnegativity. Relabelling the
chosen pair and its sign gives six such cones, whose union is $\T$.

\begin{theorem}[Weighted box distance; ACAP-01]\label{thm:box}
For any rational target $f$, including signed entries, and positive
rational scales $\tau$, the distance to $\mathcal K$ is the maximum of zero and
these eighteen quantities:
\begin{enumerate}
\item the eight coordinate cuts $-f_i/\tau_i$;
\item the four majority cuts
\[
 \frac{f_i-\sum_{v\sim i}f_v}{\tau_i+\sum_{v\sim i}\tau_v},
 \qquad i\in\{2,3,4,5\};
\]
\item the three cuts
\[
 \frac{f_0+f_6-f_2-f_4}{\tau_0+\tau_6+\tau_2+\tau_4},\quad
 \frac{f_0-f_2-f_4}{\tau_0+\tau_2+\tau_4},\quad
 \frac{f_6-f_2-f_4}{\tau_6+\tau_2+\tau_4},
 \tag{8}\label{eq:cuts}
\]
and the three obtained by $(f_0,f_6,f_2,f_4)\mapsto(f_1,f_7,f_3,f_5)$.
\end{enumerate}
A nearest point is constructed by rational minimum and maximum operations.
The distance to $\T$ is the minimum of these distances over its six regions,
with both $f$ and $\tau$ relabelled together.
\end{theorem}

\begin{proof}
Each cut bounds the possible change of a defining inequality within a
weighted box. The shortened face cuts also follow from $f_0,f_6\le f_2+f_4$,
which use nonnegativity. It remains to prove sufficiency; facet inequalities
alone would not suffice after clipping.

Let $\delta\ge0$ be at least all eighteen cuts. Put
$\underline f_i=\max(0,f_i-\delta\tau_i)$ and $\overline f_i=f_i+\delta\tau_i$.
The coordinate cuts give $0\le \underline f_i\le \overline f_i$. Write
\[
 \ell_0=\underline f_0+\underline f_6,\quad \upsilon_0=\overline f_0+\overline f_6,\qquad
 \ell_1=\underline f_1+\underline f_7,\quad \upsilon_1=\overline f_1+\overline f_7.
\]
Choose four middle entries
\[
 x_2=\min(\overline f_2,\overline f_3+\upsilon_0),\quad x_3=\min(\overline f_3,\overline f_2+\upsilon_1),\quad
 x_4=\min(\overline f_4,\overline f_5+\upsilon_0),\quad x_5=\min(\overline f_5,\overline f_4+\upsilon_1).
 \tag{9}\label{eq:middlebox}
\]
Each is in its box: for example the majority cut at $f_2$ gives
$\overline f_3+\upsilon_0\ge \underline f_2$ when $\underline f_2>0$, while nonnegativity suffices if $\underline f_2=0$.
Also $x_2-x_3,x_4-x_5\le \upsilon_0$ and $x_3-x_2,x_5-x_4\le \upsilon_1$. For example if $x_3=\overline f_3$
then $x_2\le x_3+\upsilon_0$; if $x_3=\overline f_2+\upsilon_1$ then $x_2-x_3\le-\upsilon_1\le \upsilon_0$.

The three cuts \eqref{eq:cuts} say exactly $\overline f_2+\overline f_4\ge \ell_0$, because
$\ell_0$ is the maximum of zero, $f_0-\delta\tau_0$, $f_6-\delta\tau_6$,
and $f_0+f_6-\delta(\tau_0+\tau_6)$. Thus $x_2+x_4\ge \ell_0$: if either middle
entry uses its second value in \eqref{eq:middlebox}, that entry alone is
at least $\upsilon_0\ge \ell_0$; otherwise use $\overline f_2+\overline f_4$. Similarly $x_3+x_5\ge \ell_1$.

Choose the two outer sums
\[
 S_0=\max(\ell_0,x_2-x_3,x_4-x_5),\qquad S_1=\max(\ell_1,x_3-x_2,x_5-x_4).
\]
They lie in $[\ell_i,\upsilon_i]$ and satisfy $S_0\le x_2+x_4$, $S_1\le x_3+x_5$.
Split them by
\[
 x_0=\max(\underline f_0,S_0-\overline f_6),\quad x_6=S_0-x_0,\quad
 x_1=\max(\underline f_1,S_1-\overline f_7),\quad x_7=S_1-x_1.
\]
For example $S_0\le \overline f_0+\overline f_6$ gives $x_0\le \overline f_0$, while
$S_0\ge \underline f_0+\underline f_6$ gives $x_6\ge \underline f_6$; the other bounds are identical.
The table $(x_0,x_1,x_2,x_3,x_4,x_5,x_6,x_7)$ lies in the box and satisfies
\eqref{eq:K}. Taking the least permitted $\delta$ proves attainment.
\end{proof}

\subsection{Strict faces and the clipping reduction}
For a strict majority table in the cheaper-even orientation, the coordinate
and majority cuts are nonpositive. In each region exactly one face is
violated. Thus, for $\{k,l\}=\{0,1,2,3\}\setminus\{i,j\}$,
\[
 \Gamma_\tau(F)=\min_{i<j}\max\left(0,
 \frac{b_i+b_j-a_k-a_l}{B_i+B_j+A_k+A_l},
 \frac{b_i-a_k-a_l}{B_i+A_k+A_l},
 \frac{b_j-a_k-a_l}{B_j+A_k+A_l}\right),
 \tag{10}\label{eq:strictdistance}
\]
where $A_i=\tau_{e_i}$ and $B_i=\tau_{o_i}$. In the uniform norm a face
with cheap entries $p,z$ and expensive entries $r,s$ has radius
\[
 \max\left(0,\frac{r+s-p-z}{4},\frac{r-p-z}{3},\frac{s-p-z}{3}\right).
 \tag{11}\label{eq:uniformface}
\]
If a high entry reaches zero before the face is repaired, it cannot be
decreased further. This is the source of the denominators three.

For $g>0$, \eqref{eq:strictdistance} has the equivalent level condition
\[
 (b_i-gB_i)_++(b_j-gB_j)_+\ge a_k+a_l+g(A_k+A_l)
 \quad\hbox{for every }i<j.
 \tag{12}\label{eq:level}
\]
This follows by considering whether each of $b_i-gB_i,b_j-gB_j$ is
nonnegative. If both are, the four-entry cut gives the condition; if one
is negative, the other one-sided cut does. Both cannot be negative, since
the right side is positive. In particular at most one high entry is below
its threshold. The five closed cases (none, or one specified high index)
cover all positive-gap sources, including ties. At a fixed root each is a
linear system. Across eight roots there are forty systems, a reduction
of the continuous problem rather than an exhaustive graph search.

\subsection{Real costs and a target outside the source class}
\begin{lemma}[Real-cost completion]\label{lem:completion}
The same finite closed-cone descriptions hold for responses with finite
nonnegative real cells, both for $\W$ and for $\T$.
\end{lemma}
\begin{proof}
This makes explicit the completion used in
\cite[Corollary~12.14]{compression}. Each cone in the finite cover is rational
and closed; rational points are dense in each of its faces, by solving
the active rational equalities and preserving the inactive strict inequalities.
The companion constructors use one of finitely many two-star or Sun
topologies. All cells can be capped by $\max F$: a changed assignment then
has cost at least $\max F$, while an old minimizing assignment has no cell
above its cost. For a convergent rational sequence of responses, pass to
one topology and a convergent subsequence in this bounded cell box.
The finite minimum of sums is continuous, so its limit realizes the desired
real table. Conversely rational approximation of the cells of any fixed
real network gives responses in the closed finite cover. The two inclusions
prove the extension; no continuity of a chosen hidden optimizer is needed.
\end{proof}

For example, let $f$ be any real signed target, and set
$\varepsilon=\dist_\infty(f,\mathcal W_{2,\R})$. A nearest source exists: restrict
any minimizing sequence to a bounded box and use the finite closed cover.
The triangle inequality and the uniform bounds proved next give
\[
 0\le\dist_\infty(f,\mathcal T_{2,\R})-\varepsilon
 \le\min\left\{\frac{\max_i f_i+\varepsilon}{5},
                  \frac{\sum_i f_i+8\varepsilon}{31}\right\}.
 \tag{13}\label{eq:arbitrarytarget}
\]
This is an upper estimate, not an exact arbitrary-target projection law.
The rational results below retain rational parameters and rational attainers.

\section{Uniform error: sharp constants, equality, and floors}\label{sec:uniform}

\begin{theorem}[Uniform capacity; ACAP-02]\label{thm:uniform}
For $F\in\W$,
\[
 \Gamma(F)\le\min\{M(F)/5,S(F)/31\}.
 \tag{14}\label{eq:uniformbounds}
\]
At positive gap $g$, peak equality occurs only at
$g(3,5,5,3,5,3,3,5)$, up to cube symmetries. Every total equality, up to
cube symmetries, is
\[
 g(\alpha,0,3+\alpha+\beta,\beta,8-\beta,5-\alpha-\beta,7,8-\alpha),
 \quad 0\le\alpha\le1,\quad0\le\beta\le5-\alpha.
 \tag{15}\label{eq:totalequality}
\]
The minimum total with gap $g\ge0$ and floor $c\ge0$ is
\[
 \Phi_{\boldsymbol1}(g,c)=
 \begin{cases}
 31g+c,&0\le c\le g,\\
 32g,&g\le c\le3g,\\
 8c+8g,&c\ge3g.
 \end{cases}\tag{16}\label{eq:uniformfloor}
\]
Each value has an attainer of minimum entry exactly $c$.
\end{theorem}

\begin{proof}[Proof of the constants]
The zero-gap case is immediate. Divide by the positive gap and set $g=1$.
Use the cheaper parity banks and write $H=O-E$. At most one $b_i$ is
below one, by \eqref{eq:level}. If it exists, let $j$ be its index;
otherwise choose any $j$. The three faces involving pairs among the other three highs have both
high endpoints at least one. Their four-entry gaps must be at least four:
otherwise all three terms of \eqref{eq:uniformface} are below one.
Summing these three faces and using \eqref{eq:guards} gives
\[
 12\le2(O-b_j)-E-2a_j\le E.
 \tag{17}\label{eq:E12}
\]

If all four highs are at least one, every face gap is at least four.
Their sum is $3H$, so $H\ge8$. Consequently $S=2E+H\ge32$ and
$O=E+H\ge20$, which forces $M\ge5$.
If one high entry has value $b<1$, the three faces containing it have
radius at least one precisely when their gap is at least $3+b$.
The other three have gap at least four. Thus $H\ge7+b$ and
\[
 S\ge31+b,\qquad O-b\ge19.
 \tag{18}\label{eq:smallhigh}
\]
One of the other three highs is at least $19/3>5$. This proves both constants.
The example tables \eqref{ex:two}, checked by \eqref{eq:canonicalroot}
and \eqref{eq:uniformface}, prove sharpness.
\end{proof}

\subsection{Tracking equality}
For peak five the small-high case is impossible. Hence all four highs are
five, $E=12$, $H=8$, and every face gap is four. Every pair of cheap
entries then has sum six, so every cheap entry is three. This proves the
peak equality assertion.

For total $31$, there is exactly one high below one, and it is zero by
\eqref{eq:smallhigh}. Choose an admitted root. In canonical notation set
$U=U_1+U_2+U_3$ and
\[
 A_{\rm sl}=2X-P-3T\ge0,\qquad B_{\rm sl}=2P+X-U\ge0.
 \tag{19}\label{eq:AB}
\]
These follow by selecting all $T-X_i$ or all $U_i-P$ in
\eqref{eq:canonicalroot}. Also $X\ge P$, since the sum of maxima in \eqref{eq:canonicalroot} is nonnegative. The zero high cannot be $T$: if $T<1$, each
$U_i\ge X-X_i+3$, whence $U\ge2X+9$ and $P\ge9$, $X\ge9$,
$S\ge45$. Thus relabel the private indices so $U_3=0$.
The other three highs are at least one. The relevant three face conditions
give, with $D_{\Sigma}=X_1+X_2$ and $X_{\bullet}=X_3$,
\[
 D_{\Sigma}\le T-3,\quad U_1\ge X_2+X_{\bullet}-T+4,\quad
 U_2\ge X_1+X_{\bullet}-T+4.
\]
The mixed root choice $(U_1-P,U_2-P,T-X_3)$ gives
$U_1+U_2\le P+D_{\Sigma}+2X_{\bullet}-T$, hence $P+T\ge8$. Using $A_{\rm sl}\ge0$,
\[
 \begin{split}
 S&\ge P-T+2D_{\Sigma}+3X_{\bullet}+8+U_3\\
  &\ge\tfrac52P+\tfrac72T-D_{\Sigma}+8+U_3\\
  &\ge\tfrac52(P+T)+11+U_3\ge31+U_3.
 \end{split}\tag{20}\label{eq:31chain}
\]
Equality forces $P+T=8$, $D_{\Sigma}=T-3$, $X_{\bullet}=7$, and equality in both lower
bounds on $U_1,U_2$. Put $P=\alpha$, $X_1=\beta$. The resulting table
is \eqref{eq:totalequality} at $g=1$. Its root maximum sum is
$11-\alpha+(1-\alpha)_+$ and its available capacity is $12-2\alpha$.
Thus $\alpha\le1$, while nonnegativity gives $\alpha\ge0$ and
$0\le\beta\le5-\alpha$. Conversely these conditions make the full root
inequality valid, satisfy all majority inequalities, and give all six
clipped radii equal to one. This proves the complete equality family.
In particular positive-gap total equality always has a zero entry.

\subsection{Why the floor law has a plateau}
Let the actual minimum entry be $b$. If $b\le g$, the argument for the
constants gives $S\ge31g+b$: the all-high case gives $32g$; the other
case gives \eqref{eq:smallhigh}. If $b\ge g$, all high costs are at least
$g$, so $S\ge32g$. Moreover every face gap is at least $4g$.
Since their sum is $3(O-E)$, we have $O-E\ge8g$ and $E\ge4b$, giving
$S\ge8b+8g$. These bounds give \eqref{eq:uniformfloor}; its right side
is nondecreasing in $b$, so they also apply when the prescribed $c$ is
only a lower bound.

Here are explicit attainers in lexicographic order:
\[
 F_{g,c}=\begin{cases}
 (c,c,5g+c,2g,6g,3g-c,7g,8g-c),&0\le c\le g,\\[1mm]
 \left(\begin{gathered}c,2c-g,(13g-c)/2,(3g+c)/2,\\
 (13g-c)/2,(3g+c)/2,9g-2c,8g-c\end{gathered}\right),&g\le c\le3g,\\[1mm]
 (c,c+2g,c+2g,c,c+2g,c,c,c+2g),&c\ge3g.
 \end{cases}\tag{21}\label{eq:uniformwitness}
\]
For the first interval the three forward face gaps are
$(4g,4g,3g+c)$ and the reverse gaps are $(3g+c,3g+c,4g)$.
Each smaller face has a shortened numerator $3g$, so its radius is still
$g$. The root capacity is an equality and the parity totals are
$12g,19g+c$. In the middle interval all four complementary sums are
$8g$, every face gap is $4g$, and the parity totals are $12g,20g$.
The last interval is the parity-constant table with gap $g$.
These observations verify majority, root capacity, exact gap, total and
minimum for the whole family. At $g=0$ use the constant table $c$.

The middle regime illustrates why the floor is not a constant shift:
cost can be redistributed among entries while the total stays $32g$.
Only beyond $3g$ does raising every entry's lower bound force the linear
tail $8c+8g$.

\section{Closed capacities for eight tolerance scales}\label{sec:weighted}

In this section the target gap is one. Other positive gaps follow by
homogeneity. In a canonical root put
$A_i=\tau_{e_i\xor m}$ and $B_i=\tau_{o_i\xor m}$, for an exclusive-or
label $m$. Call $U_1,U_2,U_3$ the private high entries, to distinguish them
from the common endpoint $T$. If $U_\iota$, $\iota\in\{1,2,3\}$, is clipped,
define an \emph{effective vector} by
\[
 \widehat A_i=A_i,\qquad
 \widehat B_i=\begin{cases}0,&i=\iota,\\B_i,&i\ne\iota.\end{cases}
\]
Its eight lexicographic coordinates are determined by
$\widehat\tau_{e_i\xor m}=\widehat A_i$ and
$\widehat\tau_{o_i\xor m}=\widehat B_i$.
This vector only describes linear constraints in a clipping case.
Every scale in the actual norm $\|\cdot\|_\tau$ remains strictly positive.
Set
\[
 f_i=\widehat B_0+\widehat B_i+\sum_{\substack{1\le j\le3\\j\ne i}}A_j,\quad
 n=\sum_{i=0}^3(A_i+\widehat B_i),\quad K=\sum_{i=1}^3f_i-n,
 \quad \delta_i=f_i-K.
 \tag{22}\label{eq:parameters}
\]
Write the three $\delta_i$ in decreasing order as $\delta_+,\delta_0,\delta_-$.

\begin{lemma}[Effective vector at a clipped entry]\label{lem:clippedvector}
In a private clipping case $0\le U_\iota\le B_\iota$, every table with $\Gamma_\tau\ge1$
satisfies the six linear face bounds
\[
 T+U_i-X_j-X_k\ge f_i,\qquad
 U_j+U_k-P-X_i\ge n-f_i,\quad \{i,j,k\}=\{1,2,3\}.
\]
If $U_\iota=0$ and the other highs are at least their actual thresholds,
these bounds are equivalent to all six unit-gap conditions. Any table
in this clipping case can have $U_\iota$ set to zero while retaining
majority, the root condition and a gap of at least one. Thus both
objectives may be minimized in the zero-entry form.
\end{lemma}
\begin{proof}
In \eqref{eq:level}, a pair containing the clipped high has that high's
positive part equal to zero. The other high must therefore exceed its
threshold. Dropping its nonnegative actual clipped cost gives precisely
the bound with $\widehat B_\iota=0$. Pairs not containing it are already
linear and are unchanged. When the clipped cost itself is zero this
argument is reversible, proving the equivalence.

Setting it to zero leaves the positive parts in \eqref{eq:level}
unchanged and weakens the root maxima. For example let $\iota=1$.
The only majority rows whose neighbor sums decrease are $P,X_2,X_3$.
The reverse bound $U_2+U_3\ge P+X_1+n-f_1$ implies the row at $P$;
the forward bound $T\ge X_2+X_3+f_1$ implies the other two.
The clipped high's own majority inequality becomes automatic.
All other rows are unchanged. Relabelling proves the general case.
Neither total nor peak increases.
\end{proof}

\begin{theorem}[Eight-scale capacities; ACAP-03]\label{thm:weighted}
The total capacity is the minimum of twenty-four expressions
\[
 L_S(\tau)=\min_{m\in\{0,\ldots,7\},\ \iota\in\{1,2,3\}}
 \bigl(8K+5\delta_++2\delta_0+\delta_-+3(\delta_0)_++4(\delta_-)_+\bigr).
 \tag{23}\label{eq:totalformula}
\]
For peak, in the same private branch let $j=f_\iota$ and let $v,w$ be the
other two $f$ values. Define
\[
 P_{m,\iota}=\max\left\{\begin{gathered}
 2j,j+v,j+w,2n-v-w,n,j+n-v,j+n-w,\\
 (v+w-j+2n)/3,(j+3v+w)/3,(j+v+3w)/3
 \end{gathered}\right\}.
 \tag{24}\label{eq:peakformula}
\]
There are two further, unclipped expressions. For parity $p=0,1$, use
the original, unerased scales $A_i=\tau_{e_i\xor p}$,
$B_i=\tau_{o_i\xor p}$ and put
\[
 z_i=\pos{A_i+\tfrac12\sum_jB_j-B_i},\qquad
 P^{\rm flat}_p=\tfrac12(\sum_i z_i+\max_i z_i).
 \tag{25}\label{eq:flatpeak}
\]
Then
\[
 L_M(\tau)=\min\{P^{\rm flat}_0,P^{\rm flat}_1,\min_{m,\iota}P_{m,\iota}\}.
 \tag{26}\label{eq:peakglobal}
\]
Both capacities have rational attainers of gap exactly one. Consequently
\[
 \Gamma_\tau(F)\le\min\{S(F)/L_S(\tau),M(F)/L_M(\tau)\},
\]
with sharp coefficients. All evaluations and constructions use finite rational
arithmetic; the peak construction is given in Section~\ref{sec:peak}.
\end{theorem}

The positions of the scales matter. For
$\tau=(1,2,2,1,2,1,1,2)$, substitution gives $(L_S,L_M)=(46,15/2)$;
for $\tau=(1,1,1,1,2,2,2,2)$ it gives $(42,8)$.
The two vectors have the same multiset of scales. Thus sorting all eight
scales and forgetting their locations would lose information about capacity.

\subsection{Total cost as an allocation problem}
Choose nonnegative $\theta_i$ above the three root maxima, with
$\sum\theta_i=X-P$. This is possible by \eqref{eq:canonicalroot}.
Introduce
\[
 H_S=2T-\sum\theta_i,\quad z_i^S=X_i+\theta_i-T\ge0,\quad
 \ell_i^S=P+\theta_i-U_i\ge0,\quad k_i=z_i^S-\ell_i^S.
\]
Writing $Z=\sum z_i^S$, $L=\sum\ell_i^S$, direct cancellation gives
\[
 S=8H_S+5Z-L,\quad
 T+U_i-X_j-X_k=H_S+k_i,\quad
 U_j+U_k-P-X_i=H_S+k_j+k_k.
 \tag{27}\label{eq:allocationidentities}
\]
In an unclipped branch the six gaps give
$H_S+k_i\ge f_i$, $H_S+k_j+k_k\ge n-f_i$. The same bounds hold for a
private clipped branch after the stated erasure; a positive actual clipped
entry only strengthens them. The variable $H_S$ is free and may be negative.

For any $1\le \lambda_i\le5$ with $\sum \lambda_i\ge8$, put $\sigma_{\rm d}=\sum \lambda_i-8$.
Choose $\beta_i\ge\max(0,\sigma_{\rm d}-\lambda_i)$ summing to $\sigma_{\rm d}$ and put
$\alpha_i=\lambda_i-\sigma_{\rm d}+\beta_i\ge0$. Such a choice exists: if two of the lower
bounds are positive their sum is at most $\sigma_{\rm d}$ because the remaining
$\lambda_i\le5<8$; if all three are positive use $\sum \lambda_i\le15<16$.
Combining the six gap inequalities with multipliers $\alpha_i,\beta_i$
gives $H_S$ coefficient eight and $k_i$ coefficient $\lambda_i$. Since
$5z_i^S-\ell_i^S\ge \lambda_i(z_i^S-\ell_i^S)$, we obtain
\[
 S\ge8K+\sum_i \lambda_i \delta_i.
 \tag{28}\label{eq:totaldual}
\]
The clipped cube $[1,5]^3\cap\{\sum \lambda_i\ge8\}$ has vertices
$(5,5,5)$, the three permutations of $(5,5,1)$, and the six permutations
of $(5,2,1)$. This follows by intersecting the cutting plane with the box
edges; no unlisted vertices are needed. Maximizing \eqref{eq:totaldual}
gives the sorting expression \eqref{eq:totalformula}.

Here is a matching construction. Put
\[
 h_S=\min(0,\operatorname{median}(\delta)),\quad H_S=K+h_S,\quad
 k_i=\delta_i-h_S,\quad z_i^S=(k_i)_+,\quad\ell_i^S=(-k_i)_+,
\]
and, using the symbols $R_i$ for the complementary-pair totals, set
\[
 R_0=2H_S+Z,\quad R_i=R_0+k_i,\quad J=3H_S+2Z-L=\sum f_i+Z.
 \tag{29}\label{eq:totalconstruct}
\]
Take $P=0$, $T=R_0$, $U_\iota=0$ in a clipped branch, and allocate the
other $U_i$ in $[B_i,R_i]$ with sum $J$. Set $X_i=R_i-U_i$.
Since $\sum \delta_i=n-2K$, the definitions give
$R_0=n-\min(0,\min_i \delta_i)$. Also
$k_i=\delta_i-h_S\ge\min(0,\min_j\delta_j)$, so $R_i\ge n$ for every $i$.
In particular $R_0\ge B_0$ and $R_i\ge B_i$.
The lower endpoints sum to at most $J$. The two available upper endpoints
in a clipped branch have enough room because
\[
 (3H_S+2Z)-R_i=H_S+k_j+k_k+L\ge n-f_i+L\ge0.
\]
Indeed $\sum R_i-J=3H_S+2Z$, so this is precisely
$\sum_{j\ne i}R_j\ge J$. A greedy allocation therefore suffices.
Taking $\theta_i=U_i+\ell_i^S$ recovers the root condition: indeed
$X=3H_S+2Z=J+L$, so $\sum\theta_i=X$, and
$\theta_i\ge U_i,T-X_i,0$.
The forward gaps equal $f_i$ and the reverse gaps equal $n-f_i-h_S$.
For the majority row at $U_i$, the needed inequality is $X\ge R_i$,
proved by the displayed upper-room bound. At $X_i$ it is
$k_i\le J$, which follows from $k_i\le Z\le J$.
At $T$ it is $X\ge R_0$, since $H_S+Z=(R_0+Z)/2\ge0$.
The row at $P=0$ is automatic. Its total equals the maximum
in \eqref{eq:totaldual}; this also follows separately in the three median
sign cases. Thus the lower value is attained.

An unclipped branch uses this same expression with every $B_i$ retained.
Each of its ten affine forms has coefficient between one and five on
every private $B_i$. Erasing any one of these positive coordinates strictly
lowers its optimal total. Hence an unclipped branch cannot minimize the
global total.

\subsection{The unclipped peak and removal of common clipping}
Fix an unclipped parity orientation, and suppose a table has peak $M$.
Set $t_i^P=M-a_i$, $s_i^P=M-b_i$, $S_0=\sum s_i^P$, and
$v_i^P=t_i^P+s_i^P-S_0/2$. The six gaps give
\[
 v_i^P+v_j^P\ge A_i+A_j+B_k+B_l>0.
\]
There is at most one negative $v_i^P$. Since $\sum v_i^P=O-E$,
\eqref{eq:guards} gives
\[
 2M\ge\sum v_i^P+\max v_i^P+S_0/2.
\]
Each $v_i^P\ge-S_0/2$, so clipping its possible negative entry to zero
gives a feasible nonnegative cover with
$\sum(v_i^P)_++\max(v_i^P)_+\le2M$.

Before taking positive parts, the numbers in \eqref{eq:flatpeak} have
exactly these additive pair demands and at most one is negative.
They minimize the sum-plus-maximum of a nonnegative cover. To see this,
write a competing cover as $\zeta_i+\varepsilon_i$, where $\zeta_i=A_i+\sum B/2-B_i$.
Then $\varepsilon_i+\varepsilon_j\ge0$. If some $\varepsilon_r=-\eta_{\rm cov}<0$, all other $\varepsilon_i\ge \eta_{\rm cov}$.
At least two other $\zeta_i$ are nonnegative. Thus the sum of clipped
coordinates increases by at least $\eta_{\rm cov}$, while the maximum falls by at most
$\eta_{\rm cov}$; no improvement is possible. If all $\varepsilon_i\ge0$ the comparison is
immediate. This proves the lower bound \eqref{eq:flatpeak}.

For attainment use the $z_i$ of \eqref{eq:flatpeak} and take
$b_i=M$, $a_i=M-z_i$ with
$2M=\sum z_i+\max z_i$. The root at an index of largest $z_i$ has
capacity equality. All majority inequalities hold; the pair cover gives
the gaps. The three pair demands on the other indices also give $M\ge B_i$
for each $i$, so the table is in the unclipped branch.

It remains to remove clipping at the root high $T$. For this case reset
the effective vector to $\widehat B_0=0$, $\widehat B_i=B_i$ for $i>0$,
and recompute $f_i,n$ by \eqref{eq:parameters}. Let
$F_0=\sum f_i$, $\eta_0=(A_0-A_1-A_2-A_3)_+$. Write
$U_i=X-X_i+\rho_i$, $\rho_i=f_i+y_i$, $y_i\ge0$, and $Y=X-P$.
Root capacity gives $P\ge Y+\sum \rho_i$. The reverse gaps give
$Y+y_j+y_k\ge A_0-A_1-A_2-A_3$, whence
$3Y+2\sum y_i\ge3\eta_0$. Consequently the total is at least
$5F_0+7\eta_0$ (plus the nonnegative actual $T$), and the peak at least
$F_0+4\eta_0/3$. Both bounds are attained by
\[
 P=F_0+\eta_0,\quad X_i=f_i+2\eta_0/3,\quad T=0,\quad
 U_i=F_0+4\eta_0/3.
 \tag{30}\label{eq:commonclip}
\]
For example the lower total follows from
$S\ge7Y+5\sum \rho_i$, and the lower peak from
$3M\ge4Y+3\sum \rho_i$.
Here is the re-rooting comparison in full. Write
$U=F_0+4\eta_0/3$ and let $\{r,j,k\}=\{1,2,3\}$.
At root $X_r$ the capacity slack is
\[
 \begin{split}
 &P+X_j+X_k-X_r-\bigl[\max(0,-X_r,U-P)\\
 &\hspace{34mm}+\max(0,U-X_r,U-X_j)
                  +\max(0,U-X_r,U-X_k)\bigr]\\
 &=\min(f_r,f_j)+\min(f_r,f_k)-2f_r\\
 &=-(f_r-f_j)_+-(f_r-f_k)_+.
 \end{split}
\]
Indeed the first maximum is $\eta_0/3$, and the other two are
$U-\min(X_r,X_j)$ and $U-\min(X_r,X_k)$.
Choose a minimizing $f_r$; the slack is zero, including ties.
Relative to this root the same zero high $T$ is private. No cost or true
tolerance changes. Thus its retained private branch has objective no
larger than the common-clipped optimum, for both total and peak.
This completes the reduction to \eqref{eq:totalformula}
and \eqref{eq:peakglobal}, subject to the private-peak lemma proved next.

At a globally minimizing constructed table the gap is exactly one:
if it were larger, positive scaling down to gap one would reduce the
objective. The private peak construction in fact has a tight shortened
face cut directly. A total minimizer can be chosen with $P=U_\iota=0$,
two adjacent vertices of the assignment cube; these indices do not
refer to edges in the network graph.

\section{An analytical proof of the private peak formula}\label{sec:peak}

The old proof of this lemma interpolated thirty parameter vertices. The
following construction explains why the formula works. Seven effective
tolerances enter the constraints through only four sums. Three face gaps
can be made tight at once; the remaining freedom is a single nonnegative
adjustment $s$. After choosing it in an interval, we divide one total among
three entries so that no entry exceeds the proposed peak.

\paragraph{Local notation.}
Relabel the clipped private index to $1$. Throughout this section the entry
names mean precisely
\[
 (p,V,U,q,0,r,l,t)=(P,U_3,U_2,X_1,U_1,X_2,X_3,T),\qquad U_1=0.
\]
The letters $\Upsilon,\Lambda,\omega,\Delta_w,\Delta_v$ introduced below
are local proof auxiliaries, not tolerance scales or table entries.
Define
\[
 \begin{array}{lll}
 G_1=t-r-l-j,&G_2=t+U-q-l-v,&G_3=t+V-q-r-w,\\
 G_4=U-p-l-n+w,&G_5=V-p-r-n+v,&G_6=U+V-p-q-n+j.
 \end{array}\tag{31}\label{eq:peakgaps}
\]
To obtain these six slacks, pair the four high indices in
\eqref{eq:level}. For the pairs $\{0,1\},\{0,2\},\{0,3\}$ the
left sides give $G_1,G_2,G_3$; for $\{1,2\},\{1,3\},\{2,3\}$ they
give $G_4,G_5,G_6$. The first, fourth and fifth use
$(U_1-B_1)_+=0$, as justified in Lemma~\ref{lem:clippedvector}.
The aggregate parameters are
\[
 \begin{split}
 j&=B_0+A_2+A_3,\\
 v&=B_0+B_2+A_1+A_3,\\
 w&=B_0+B_3+A_1+A_2,\\
 n&=A_0+A_1+A_2+A_3+B_0+B_2+B_3.
 \end{split}
\]
In particular $0\le j,v,w\le n$ and $j\le v+w$.

\begin{lemma}[Four-parameter peak construction; ACAP-04]\label{lem:peak}
On the real parameter cone $0\le j,v,w\le n$, $j\le v+w$, the least
peak among nonnegative majority tables $(p,V,U,q,0,r,l,t)$ satisfying
the root capacity and $G_i\ge0$ is the maximum $M_*$ in
\eqref{eq:peakformula}. The following construction works for every
$M\ge M_*$, including degenerate parameter boundaries.
\end{lemma}

\begin{proof}[Ten lower bounds]
The root condition for this table is
\[
 q+r+l-p\ge(t-q)_++\max(0,U-p,t-r)+\max(0,V-p,t-l).
 \tag{32}\label{eq:peakroot}
\]
Its choices imply nonnegativity of
\[
 \begin{array}{ll}
 \Upsilon_0=q+2r+2l-2t,& \Upsilon_v=2q+r+2l-2t-U,\\
 \Upsilon_w=2q+2r+l-2t-V,& \Upsilon_n=p+q+r+l-U-V,\\
 D_2=p+q+r+2l-t-U,& D_3=p+q+2r+l-t-V,\\
 \Upsilon_t=p+2q+r+l-t-U-V.&
 \end{array}
\]
For $\Upsilon_0,D_2,D_3$, add the nonnegative $p$ to the corresponding root
slack; the other four expressions are root slacks directly.
Let $H_q=M-q$, $H_U=M-U$, $H_V=M-V$, $H_t=M-t$.
Each row of the table is an identity; its right side is nonnegative.
It proves the corresponding term of $M_*\le M$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Difference & Nonnegative sum equal to it\\\midrule
$M-2j$ & $\Upsilon_0+2G_1+H_q$\\
$M-j-v$ & $\Upsilon_v+G_1+G_2+H_q$\\
$M-j-w$ & $\Upsilon_w+G_1+G_3+H_q$\\
$M-2n+v+w$ & $p+\Upsilon_n+G_4+G_5+H_q$\\
$M-n$ & $\Upsilon_n+G_2+G_5+H_t$\\
$M-j-n+v$ & $D_3+G_1+G_5+H_q$\\
$M-j-n+w$ & $D_2+G_1+G_4+H_q$\\
$3M-v-w+j-2n$ & $2\Upsilon_t+G_1+G_2+G_3+2G_6+H_U+H_V+H_t$\\
$3M-j-3v-w$ & $2\Upsilon_v+G_1+3G_2+G_3+H_U+H_V+H_t$\\
$3M-j-v-3w$ & $2\Upsilon_w+G_1+G_2+3G_3+H_U+H_V+H_t$\\\bottomrule
\end{tabular}
\end{center}
\end{proof}

\begin{proof}[An attaining construction]
Fix $M\ge M_*$. Define
\[
 \begin{gathered}
 \Delta_w=n-w,\quad \Delta_v=n-v,\quad \omega=v+w-n,\quad
 \Upsilon=\min\{M,(3M-v-w+j)/2\},\\
 s=\max(0,2j+\omega-\Upsilon),\quad \beta=\Delta_w+s,\quad\gamma=\Delta_v+s,\\
 \Lambda=\max(j,\beta)+\max(j,\gamma),\quad k=(\omega-s)_+,\\
 q=\Lambda+k,\qquad z=q+\omega-j-s.
 \end{gathered}\tag{33}\label{eq:peakstep1}
\]
We shall prove $q\le \Upsilon$, $q+s\le2M-n+j$, and $z\ge0$ before splitting
$z$ into cost entries. Expanding the maxima in $q$ gives
\[
 q=\max\{2j,j+\Delta_w+s,j+\Delta_v+s,\Delta_w+\Delta_v+2s,
               2j+\omega-s,j+v,j+w,n+s\}.
 \tag{34}\label{eq:qexpand}
\]

\emph{First interval: choose $s$.}
The ten bounds defining $M_*$ imply
\[
 \Upsilon\ge\max(2j,j+v,j+w,n,2n-v-w,j+n-v,j+n-w).
 \tag{35}\label{eq:Cbounds}
\]
For the second argument of $\Upsilon$, the comparisons with $j+v,j+w$ use
the last two terms of $M_*$. For $2j$, add $M\ge j+v$, $M\ge j+w$,
$M\ge j$. For $n$, use $3M\ge v+w-j+2n$. For $2n-v-w$, add
$2M\ge2n$ to $M\ge2n-v-w$. For $j+n-v$, if $j\le v$ use $\Upsilon\ge n$;
otherwise use $M\ge j+n-v$ and
$3(j+n-v)-(j+2n-v+w)=2(j-v)+n-w\ge0$. The comparison for $j+n-w$
is the same. The first argument $M$ already has all seven bounds.

By \eqref{eq:qexpand}, the desired inequalities on $q$ hold if
\[
 \max(0,2j+\omega-\Upsilon)\le
 \min\{\Upsilon-j-\Delta_w,\Upsilon-j-\Delta_v,(\Upsilon-\Delta_w-\Delta_v)/2,\Upsilon-n,
                         (2M-3n+j+v+w)/3\}.
 \tag{36}\label{eq:sinterval}
\]
Each right-hand term is nonnegative by \eqref{eq:Cbounds} and
$2M\ge3n-v-w$, obtained by adding the fourth and fifth bounds on $M$.
Comparing $2j+\omega-\Upsilon$ with the first four right-hand terms requires
\[
 2\Upsilon\ge3j+v,\quad2\Upsilon\ge3j+w,\quad
 3\Upsilon\ge4j+v+w,\quad2\Upsilon\ge2j+v+w.
\]
These follow by adding $\Upsilon\ge2j,j+v,j+w$. The last comparison is
$2M+3\Upsilon\ge5j+2v+2w$, which follows since both $M,\Upsilon\ge j+\max(v,w)$.
Thus \eqref{eq:sinterval} holds for the stated $s$.
For clarity, the extra upper bounds obtained from $q+s$ in
\eqref{eq:qexpand}, apart from its $\Delta_w+\Delta_v+2s$ term, are weaker than
$s\le \Upsilon-n$; use $\Upsilon\le M$ and $M\ge n,v,w,2j$.
The constant term $2j+\omega$ requires
$2M-n+j\ge2j+\omega$, which is the sum of $M\ge j+v,j+w$.
This verifies both $q\le \Upsilon$ and $q+s\le2M-n+j$ explicitly.
Also $q\ge\beta+\gamma$, so $z\ge n-j+s\ge0$.

\emph{Second interval: split $z$.}
Put
\[
 \begin{gathered}
 p=(z+j-M)_+,\qquad r=(z-M+\beta)_+,\qquad l=z-p-r,\\
 t=j+r+l,\qquad U=\beta+p+l,\qquad V=\gamma+p+r.
 \end{gathered}
 \tag{37}\label{eq:peakstep2}
\]
The available interval for $p$ is
\[
 (z+j-M)_+\le p\le
 \min\{z,k,M-\beta,M-\gamma,2M-\beta-\gamma-z\}.
 \tag{38}\label{eq:pinterval}
\]
It is nonempty. Indeed $M\ge q\ge \Lambda\ge\beta,\gamma,2j$.
The bound $p\le z$ follows from $M\ge j$; $p\le k$ follows from
$q=\Lambda+(\omega-s)_+\le M$. The two individual peak bounds use
$2M\ge q+v,q+w$ and
$z+j+\beta=q+v$, $z+j+\gamma=q+w$.
For the last upper bound use both
\[
 \beta+\gamma+z=q+n-j+s\le2M,\qquad
 2z+j+\beta+\gamma=2q+v+w-j\le3M.
\]
These handle respectively the zero and nonzero arguments in the positive
part defining $p$. Thus the chosen $p$ lies in the interval.
The remaining sum $r+l=z-p$ can be split with
$r\le M-\gamma-p$, $l\le M-\beta-p$; the positive-part choice in
\eqref{eq:peakstep2} is exactly the least $r$ meeting the latter bound.
Hence all entries are in $[0,M]$.

\emph{Verify the response conditions.}
Substitution in \eqref{eq:peakgaps} gives $(G_1,\ldots,G_6)=(0,0,0,s,s,s)$.
The root maximum sum in \eqref{eq:peakroot} is $(t-q)_++r+l+\Lambda$.
Its required inequalities are $q-p\ge \Lambda$ and $2q-z\ge \Lambda+j$;
these follow from $p\le k$ and $k\ge \omega-s$.
For the majority rows at $t,U,V$ use $q\ge j,\beta,\gamma$.
The neighbor sum at $q$ is $t+U+V=2q+v+w-j\ge q$.
The row at $p$ follows from $U+V\ge p$, those at $r,l$ from
$t\ge r,l$, and the zero row is automatic.

Finally $t\ge j\ge B_0$, $U\ge n-w\ge B_2$, $V\ge n-v\ge B_3$.
Thus this is a valid private branch table. The tight shortened face
corresponding to $G_1=0$ gives actual weighted gap one.
If a candidate branch table originally has positive clipped entry $U_1$,
setting it to zero weakens the root maxima and leaves the effective
gap lower bounds valid. The potentially affected majority rows at $p,r,l$
are implied by $G_6,G_1$ and nonnegativity. Its peak cannot increase.
This justifies using the zero-entry form for the branch optimum and
completes the proof.
\end{proof}

\paragraph{A worked construction.}
Take all actual tolerance scales equal to one and clip $U_1$.
Then $(j,v,w,n)=(3,4,4,7)$, so $M_*=7$. Equations
\eqref{eq:peakstep1} give
\[
 (\Delta_w,\Delta_v,\omega,\Upsilon,s,\beta,\gamma,\Lambda,k,q,z)=(3,3,1,7,0,3,3,6,1,7,5).
\]
The split \eqref{eq:peakstep2} gives $(p,r,l)=(1,1,3)$ and the literal
table $(1,5,7,7,0,1,3,7)$. Its peak is seven, total thirty-one, and
uniform error one. Thus the private clipped case attains the least total;
the global peak formula instead selects the flat table in
\eqref{ex:two}, whose peak is five. Both choices are visible in the joint
budget theorem below.

\begin{remark}[What the replacement removes]
The proof has no normalized parameter polytope, active-basis enumeration,
vertex list, or interpolation recursion. The ten inequalities and the two
intervals are explicit for all real parameters in the lemma. The earlier
thirty-vertex argument is retained in the project archive as comparison
evidence. It is not a premise of the paper or a dependency of the public
checking routes.
\end{remark}

\section{The total-cost law with eight scales and a floor}\label{sec:floor}

A floor removes some of the benefit of setting a clipped high cost to
zero.  Nevertheless, the optimization still has only five cases per
parity orientation.  The mechanism is as follows.  In the unclipped case
we first redistribute costs inside complementary pairs, then solve a
four-variable covering problem.  In a clipped case we show directly that
all three surplus gap slacks can be set to zero.  These two reductions
give the closed formula below.

We keep $g,c,E,O$ in their earlier meanings: prescribed positive gap,
floor, low-parity total, and high-parity total.  The superscripts
$\mathrm f$ and $\mathrm{cl}$ mark notation local to this section.
For a parity orientation $\varepsilon\in\{0,1\}$, put
$A_i^{\mathrm f}=\tau_{e_i\xor\varepsilon}$ and
$B_i^{\mathrm f}=\tau_{o_i\xor\varepsilon}$.  These are the original
positive tolerance scales; none is erased.  The actual low and high
costs in this orientation are $a_i,b_i$, paired by complementation.

\subsection{The formula and its parameters}
For $g>0$ define the four pair demands and four lower bounds
\[
 w_i^{\mathrm f}=g\left(B_i^{\mathrm f}
       +\tfrac12\sum_j A_j^{\mathrm f}-A_i^{\mathrm f}\right),
 \qquad W_{\mathrm f}=\sum_iw_i^{\mathrm f}=g\sum_v\tau_v,
 \qquad \ell_i=c+\max(c,gB_i^{\mathrm f}).
\]
The individual $w_i^{\mathrm f}$ may be negative.  Let
$\ell_{[1]}\ge\cdots\ge\ell_{[4]}$ be the sorted lower bounds.  Define
\begin{align}
 a_0^{\mathrm f}&=\sum_i\ell_i,\nonumber\\
 a_1^{\mathrm f}&=\max\left\{8c,\ 4\max_i(W_{\mathrm f}-w_i^{\mathrm f}),
 2\max_{i<j}\bigl(W_{\mathrm f}-w_i^{\mathrm f}-w_j^{\mathrm f}
                  +\max(\ell_i,\ell_j)\bigr),
 \ell_{[1]}+\ell_{[2]}+\ell_{[3]}\right\},\nonumber\\
 a_2^{\mathrm f}&=\ell_{[1]}+\ell_{[2]},\nonumber\\
 a_3^{\mathrm f}&=\max\left\{2\max_{i<j}
     (W_{\mathrm f}-w_i^{\mathrm f}-w_j^{\mathrm f}),\ \max_i\ell_i\right\},
 \qquad a_4^{\mathrm f}=0,\nonumber\\
 b_1^{\mathrm f}&=2\max_{i<j}
   (W_{\mathrm f}-w_i^{\mathrm f}-w_j^{\mathrm f}+\ell_i+\ell_j),\nonumber\\
 b_3^{\mathrm f}&=4\max_i(W_{\mathrm f}-w_i^{\mathrm f}+\ell_i).
 \tag{39}\label{eq:flooralphas}
\end{align}
The unclipped alternative for this orientation is
\[
 \mathsf U_\varepsilon=
 \max\left\{a_0^{\mathrm f},\
       \max_{1\le q\le4}(a_q^{\mathrm f}+qW_{\mathrm f}),\
       \max_{\substack{p\in\{1,3\}\\1\le q\le4}}
           \frac{p a_q^{\mathrm f}+q b_p^{\mathrm f}}{p+q}\right\}.
 \tag{40}\label{eq:floorU}
\]
There are thirteen outer terms.  The nested maxima are part of their
definitions, not additional optimizations.

For a specified clipped high index $k$, put
$I=\{0,1,2,3\}\setminus\{k\}$ and define
\[
 t_i^{\mathrm{cl}}=g\left(B_i^{\mathrm f}
                    +\sum_{j\in I\setminus\{i\}}A_j^{\mathrm f}\right),
 \quad J_{\mathrm{cl}}=\sum_{i\in I}t_i^{\mathrm{cl}},
 \quad s_{\mathrm{cl}}=\min_{i\in I}t_i^{\mathrm{cl}},
 \quad \rho_{\mathrm{cl}}=
              g\left(\sum_{i\in I}A_i^{\mathrm f}-A_k^{\mathrm f}\right).
\]
The signed parameter $\rho_{\mathrm{cl}}$ need not be positive; all three
$t_i^{\mathrm{cl}}$ are positive.  When $c\le gB_k^{\mathrm f}$ set
\begin{align}
 \mathsf C_{\varepsilon,k}=\max\{&c+5J_{\mathrm{cl}}-7\rho_{\mathrm{cl}},
 5c+5J_{\mathrm{cl}}-4s_{\mathrm{cl}}-3\rho_{\mathrm{cl}},\nonumber\\[-2pt]
 &11c+2J_{\mathrm{cl}}-s_{\mathrm{cl}},\
              (23c+3J_{\mathrm{cl}})/2\}.
 \tag{41}\label{eq:floorC}
\end{align}
Set this alternative to $+\infty$ if $c>gB_k^{\mathrm f}$.
Equality at a clipping threshold is included.

\begin{theorem}[Eight-scale floor law; ACAP-05]\label{thm:floor}
For $\tau\in\Q_{>0}^8$, $g\in\Q_{>0}$ and $c\in\Q_{\ge0}$,
\[
 \Phi_\tau(g,c)=\min\{\mathsf U_0,\mathsf U_1,
       \mathsf C_{\varepsilon,k}:\varepsilon=0,1,\ k=0,1,2,3\}.
 \tag{42}\label{eq:floorformula}
\]
Every finite alternative has a rational attainer of gap exactly $g$ and
minimum entry exactly $c$.  At $g=0$ the value is $8c$.
\end{theorem}

The proof first solves the superlevel problem $\Gamma_\tau\ge g$.
We then prove exact gap at the constructed minima.  This distinction
avoids assuming attainment of an exact-gap slice while deriving a lower
bound.

\subsection{Why redistribution within pairs is legitimate}
Write
\[
 z_i=a_i+b_i,\qquad \mathcal S=\sum_i z_i,
 \qquad d_i^{\mathrm f}=\max(c,gB_i^{\mathrm f}).
\]
In the unclipped case $b_i\ge gB_i^{\mathrm f}$, so the six level
conditions are
\[
 z_i+z_j\ge E+
     g(B_i^{\mathrm f}+B_j^{\mathrm f}+A_k^{\mathrm f}+A_l^{\mathrm f}),
 \qquad\{i,j,k,l\}=\{0,1,2,3\}.
 \tag{43}\label{eq:floorpairs}
\]
The full majority and parity conditions in this indexing are
$z_i\le E$ and $E\le O\le2E$.  Thus they depend only on $E$ and the
pair sums, rather than on the allocation inside a pair.

\begin{lemma}[Move an admitted root to the floor]
\label{lem:floor-root-move}
An unclipped feasible table with an admitted root $h$ can be replaced by
one with $a_h=c$, preserving $E$, every $z_i$, and its total cost.
It remains feasible and the same root remains admitted.
\end{lemma}
\begin{proof}
Put $\delta=a_h-c$.  There is nothing to do if $\delta=0$.
For $j\ne h$ the amount transferable from $b_j$ to $a_j$ is
$R_j=b_j-d_j^{\mathrm f}\ge0$.  For two indices $i,j\ne h$, let $l$
be the third index other than $h$.  By \eqref{eq:floorpairs} and
$d_i^{\mathrm f}+d_j^{\mathrm f}\le2c+g(B_i^{\mathrm f}+B_j^{\mathrm f})$,
\[
 R_i+R_j\ge a_h+a_l-2c+g(A_h^{\mathrm f}+A_l^{\mathrm f})
   =\delta+(a_l-c)+g(A_h^{\mathrm f}+A_l^{\mathrm f})>\delta.
\]
Adding the three pair bounds gives $\sum_{j\ne h}R_j>3\delta/2$.
Choose transfers $0\le\eta_j\le R_j$ with
$\sum_{j\ne h}\eta_j=\delta$.  Then $\eta_j\le\delta$.  Replace
\[
 a_h\mapsto a_h-\delta=c,\quad b_h\mapsto b_h+\delta,
 \qquad a_j\mapsto a_j+\eta_j,\quad b_j\mapsto b_j-\eta_j.
\]
Floors, high thresholds, $E$, and the four pair sums are preserved.
For the root test, its $j$th maximum is
$\max(0,b_j-a_h,b_h-a_j)$.  Both nonzero branches increase by
$\delta-\eta_j\ge0$, so this maximum increases by at most
$\delta-\eta_j$.  Their total increase is at most $2\delta$.
The root budget $E-2a_h$ increases by exactly $2\delta$.
Thus root admission is preserved as well.
\end{proof}

At a root with $a_h=c$ the identity
\[
 \max(0,b_j-c,b_h-a_j)=\max(z_j,z_h)-a_j-c
\]
holds because $b_j\ge c$.  Summing gives the equivalent root test
\[
                 \sum_{j\ne h}\max(z_j,z_h)\le2E.
\]
Its left side is at least $\mathcal S-z_i$ for every $i$: for $i=h$
select the $z_j$ branches, and for $i\ne h$ select $z_h$ in the $i$th
term and $z_j$ in the other terms.  Consequently every feasible unclipped table has the four \emph{complementary guards}
$z_i\ge\mathcal S-2E$; the move of Lemma~\ref{lem:floor-root-move} preserves $E$ and every $z_i$.

\begin{lemma}[The guards are sufficient after reallocation]
\label{lem:floor-guard-reallocation}
Suppose $E\ge4c$, $z_i\ge\ell_i$, the six inequalities
\eqref{eq:floorpairs}, and the four guards
$z_i\ge\mathcal S-2E$ hold.  There is an allocation
$z_i=a_i+b_i$ with these pair sums and low total $E$, with all floors
and thresholds satisfied and with an admitted root of cost $c$.
It satisfies the full majority and parity conditions.
\end{lemma}
\begin{proof}
Choose $h$ minimizing $z_h$ and set $a_h=c$.  Then
$\sum_{j\ne h}\max(z_j,z_h)=\mathcal S-z_h\le2E$.
For the other lows we need
\[
           c\le a_j\le z_j-d_j^{\mathrm f},
             \qquad\sum_{j\ne h}a_j=E-c.
\]
The intervals are nonempty since $z_j\ge\ell_j=c+d_j^{\mathrm f}$.
Their lower endpoints sum to $3c\le E-c$.  To check the upper
endpoints, add the three pair inequalities with indices other than $h$:
\[
 \sum_{j\ne h}z_j\ge\frac32E+g\sum_{j\ne h}B_j^{\mathrm f}
             +\frac g2\left(3A_h^{\mathrm f}
                                  +\sum_{j\ne h}A_j^{\mathrm f}\right).
\]
Subtracting $\sum_{j\ne h}d_j^{\mathrm f}
 \le3c+g\sum_{j\ne h}B_j^{\mathrm f}$ shows that the upper endpoints
sum to at least $3E/2-3c\ge E-c$.  Filling the intervals successively
therefore gives the required allocation, rational when the data are
rational.  Set $b_i=z_i-a_i$; the preceding root identity proves
admission.

For completeness, the full-cone inequalities follow from the same
data.  For any $i$, choose a pair $j,k$ among the other indices, and
let $l$ be the remaining index.  Their positive-demand pair inequality
gives $z_j+z_k>E$, whereas the guard for $l$ gives
$z_i+z_j+z_k\le2E$.  Hence $z_i<E$.  Adding all six pair inequalities
gives $\mathcal S>2E$.  Finally any guard and $z_i<E$ give
$\mathcal S\le2E+z_i<3E$.  Since $O=\mathcal S-E$, these are exactly
$E<O<2E$ and the eight majority inequalities $z_i<E$.
\end{proof}

The lemmas prove an equality of optimized values.  They do not assert
that the guards decide membership of an arbitrary table before its
low and high costs have been redistributed.

\subsection{The covering problem and the seven affine lines}
Set
\[
 H_{\mathrm f}=E/2,\qquad y_i=z_i-H_{\mathrm f},\qquad
 \Theta=\sum_i y_i=\mathcal S-2E.
\]
Then \eqref{eq:floorpairs} becomes
$y_i+y_j\ge w_i^{\mathrm f}+w_j^{\mathrm f}$.
Writing $y_i=w_i^{\mathrm f}+\xi_i$, all remaining conditions become
\[
 \xi_i+\xi_j\ge0,\quad
 \xi_i\ge L_i^{\mathrm f}:=
                \max(\Theta,\ell_i)-H_{\mathrm f}-w_i^{\mathrm f},
 \quad \sum_i\xi_i=\Theta-W_{\mathrm f},\quad H_{\mathrm f}\ge2c.
\]

\begin{lemma}[Four-variable signed cover]\label{lem:floor-signed-cover}
For four arbitrary real lower bounds $L_i^{\mathrm f}$, the least sum
of four numbers $\xi_i\ge L_i^{\mathrm f}$ with
$\xi_i+\xi_j\ge0$ is
\[
 D_{\mathrm f}(L^{\mathrm f})=
 \max\left\{0,\ \max_iL_i^{\mathrm f},\
        \max_{i<j}(L_i^{\mathrm f}+L_j^{\mathrm f}),\
        \sum_iL_i^{\mathrm f}\right\}.
 \tag{44}\label{eq:signedcover}
\]
Every larger sum is attainable, and rational bounds have rational
attainers.
\end{lemma}
\begin{proof}
The total is nonnegative by adding two disjoint pair inequalities.
The sum of the three coordinates outside any singleton is nonnegative
by adding their three pair inequalities and dividing by two.  The pair
complement of a specified pair is also nonnegative.  These observations
give respectively the zero, singleton, pair, and all-coordinate lower
bounds in \eqref{eq:signedcover}.

For attainment sort $L_1^{\mathrm f}\ge\cdots\ge L_4^{\mathrm f}$.
If $L_2^{\mathrm f}\le0$, take
$(\max(L_1^{\mathrm f},0),0,0,0)$.  If $L_4^{\mathrm f}\ge0$, take
the lower bounds themselves.  In the remaining case put
$v_{\mathrm{cov}}=\min(-L_4^{\mathrm f},\max(L_3^{\mathrm f},0))$
and take
\[
 (L_1^{\mathrm f},L_2^{\mathrm f},
                   \max(L_3^{\mathrm f},v_{\mathrm{cov}}),-v_{\mathrm{cov}}).
\]
Its smallest pair sum is nonnegative.  If $L_3^{\mathrm f}\le0$ or
$L_3^{\mathrm f}\le-L_4^{\mathrm f}$, its sum is
$L_1^{\mathrm f}+L_2^{\mathrm f}$; otherwise it is
$\sum_iL_i^{\mathrm f}$.  These are the corresponding maxima in
\eqref{eq:signedcover}.  Undo the sorting.  Adding a nonnegative
surplus to one coordinate attains any larger sum.
\end{proof}

Feasibility for fixed $\Theta,H_{\mathrm f}$ is now precisely
$\Theta\ge W_{\mathrm f}$,
$D_{\mathrm f}(L^{\mathrm f})\le\Theta-W_{\mathrm f}$, and
$H_{\mathrm f}\ge2c$.  We expand these bounds explicitly; this is the
step that produces the coefficients in \eqref{eq:flooralphas}.
Write $V=4H_{\mathrm f}+\Theta$ for the objective.
\begin{enumerate}
\item A singleton term $L_i^{\mathrm f}\le\Theta-W_{\mathrm f}$ gives
\[
 H_{\mathrm f}\ge W_{\mathrm f}-w_i^{\mathrm f},\qquad
 H_{\mathrm f}\ge W_{\mathrm f}-w_i^{\mathrm f}+\ell_i-\Theta.
\]
Multiplying by four and adding $\Theta$ gives the lines
$4(W_{\mathrm f}-w_i^{\mathrm f})+\Theta$ and
$4(W_{\mathrm f}-w_i^{\mathrm f}+\ell_i)-3\Theta$.

\item A pair term gives
\[
 2H_{\mathrm f}\ge W_{\mathrm f}-w_i^{\mathrm f}-w_j^{\mathrm f}
                +\max(\Theta,\ell_i)+\max(\Theta,\ell_j)-\Theta.
\]
Selecting respectively two $\Theta$ branches, one of each kind,
or two $\ell$ branches gives the following objective bounds:
\begin{align*}
 V&\ge2(W_{\mathrm f}-w_i^{\mathrm f}-w_j^{\mathrm f})+3\Theta,\\
 V&\ge2(W_{\mathrm f}-w_i^{\mathrm f}-w_j^{\mathrm f}
                          +\max(\ell_i,\ell_j))+\Theta,\\
 V&\ge2(W_{\mathrm f}-w_i^{\mathrm f}-w_j^{\mathrm f}
                          +\ell_i+\ell_j)-\Theta.
\end{align*}

\item The all-coordinate term gives
$4H_{\mathrm f}\ge\sum_i\max(\Theta,\ell_i)-\Theta$, or
\[
 V\ge\sum_i\max(\Theta,\ell_i)
 =\max\left\{\sum_i\ell_i,\
 \ell_{[1]}+\ell_{[2]}+\ell_{[3]}+\Theta,\
 \ell_{[1]}+\ell_{[2]}+2\Theta,\
 \ell_{[1]}+3\Theta,\ 4\Theta\right\}.
\]
Here the largest sum of a specified number of $\ell$ branches uses
that many largest $\ell_i$.

\item The floor bound gives $V\ge8c+\Theta$.
\end{enumerate}
Grouping exactly these lines by slope proves that, at a fixed
$\Theta\ge W_{\mathrm f}$, the least objective is
\[
 \max\{a_0^{\mathrm f},a_1^{\mathrm f}+\Theta,
 a_2^{\mathrm f}+2\Theta,a_3^{\mathrm f}+3\Theta,4\Theta,
 b_1^{\mathrm f}-\Theta,b_3^{\mathrm f}-3\Theta\}.
 \tag{45}\label{eq:floorseven}
\]
Thus the coefficients are obtained by elementary expansion, rather than
by enumerating a computed parameter fan.

To minimize \eqref{eq:floorseven}, combine each increasing line
$a_q^{\mathrm f}+q\Theta$ with each decreasing line
$b_p^{\mathrm f}-p\Theta$.  Their weighted average is the constant
$(p a_q^{\mathrm f}+q b_p^{\mathrm f})/(p+q)$.
The boundary $\Theta\ge W_{\mathrm f}$ gives
$a_q^{\mathrm f}+qW_{\mathrm f}$.  Together with $a_0^{\mathrm f}$,
these prove the lower bound \eqref{eq:floorU}.
Conversely let $V=\mathsf U_\varepsilon$ and choose
\[
 \Theta=\max\left(W_{\mathrm f},b_1^{\mathrm f}-V,
                           \frac{b_3^{\mathrm f}-V}{3}\right),
 \qquad H_{\mathrm f}=\frac{V-\Theta}{4}.
\]
The boundary and weighted-average bounds in \eqref{eq:floorU} say
that each of the three candidates for $\Theta$ is at most
$(V-a_q^{\mathrm f})/q$, for every $q=1,\ldots,4$.
Consequently all seven lines are at most $V$.  Apply
Lemma~\ref{lem:floor-signed-cover}, add surplus to attain the required
sum $\Theta-W_{\mathrm f}$, recover $E,z$, and apply
Lemma~\ref{lem:floor-guard-reallocation}.  This constructs a table
of total $V$ with minimum entry exactly $c$.

\begin{lemma}[Exact gap in the unclipped alternative]
\label{lem:floor-exact-unclipped}
An optimum of the unclipped superlevel problem has a tight pair
inequality \eqref{eq:floorpairs}.  Its gap is therefore exactly $g$.
\end{lemma}
\begin{proof}
If all six pair inequalities were strict, some $z_i$ would exceed
$\ell_i$.  Indeed, two costs both equal to their lower bounds obey
\[
 \ell_i+\ell_j\le4c+g(B_i^{\mathrm f}+B_j^{\mathrm f})
 \le E+g(B_i^{\mathrm f}+B_j^{\mathrm f}),
\]
which cannot meet the positive additional $A$ demand in
\eqref{eq:floorpairs}.  Lower one nonbinding $z_i$ a sufficiently
small amount, holding $E$ fixed.  Its own guard is unchanged, since
$\mathcal S$ decreases by the same amount; all other guards relax.
Its floor bound and all strict pair inequalities remain valid.
Lemma~\ref{lem:floor-guard-reallocation} would then produce a smaller
feasible total, a contradiction.

For a tight pair $i,j$, with complementary indices $k,l$, the ordinary
face numerator is exactly
$g(B_i^{\mathrm f}+B_j^{\mathrm f}+A_k^{\mathrm f}+A_l^{\mathrm f})$.
Subtracting $b_j\ge gB_j^{\mathrm f}$ shows that its $i$th shortened
numerator is at most $g(B_i^{\mathrm f}+A_k^{\mathrm f}+A_l^{\mathrm f})$;
the other shortened numerator is treated symmetrically.
That face distance is exactly $g$, while all other face distances are
at least $g$.  The minimum over faces is therefore $g$.
\end{proof}

\subsection{The clipped alternative: root test and cost allocation}
Fix the clipped index $k$ and retain the demands
$t_i^{\mathrm{cl}},J_{\mathrm{cl}},s_{\mathrm{cl}},\rho_{\mathrm{cl}}$
defined above.  Write its actual entries as
$q_{\mathrm{cl}}=b_k$ and $d_{\mathrm{cl}}=a_k$.
For $i\in I$ write $\alpha_i^{\mathrm{cl}}=a_i$ and
$P_{\mathrm{cl}}=\sum_{i\in I}\alpha_i^{\mathrm{cl}}$.
The three one-sided level inequalities involving $k$ are exactly
\[
 b_i=P_{\mathrm{cl}}-\alpha_i^{\mathrm{cl}}
                     +t_i^{\mathrm{cl}}+x_i,\qquad x_i\ge0.
\]
Put $u_i=t_i^{\mathrm{cl}}+x_i$,
$U_{\mathrm{cl}}=\sum_{i\in I}u_i=J_{\mathrm{cl}}+X_x$,
$X_x=\sum_{i\in I}x_i$, and $m_x=\max_{i\in I}x_i$.
An ordinary pair $i,j\in I$, with third index $l\in I$, has ordinary
gap numerator $P_{\mathrm{cl}}-d_{\mathrm{cl}}+u_i+u_j$.
Subtracting its required demand gives
$P_{\mathrm{cl}}-d_{\mathrm{cl}}+\rho_{\mathrm{cl}}+x_i+x_j$.
Thus the other three level inequalities are precisely
\[
 d_{\mathrm{cl}}\le P_{\mathrm{cl}}+\rho_{\mathrm{cl}}+X_x-m_x.
\]
The total cost is $3P_{\mathrm{cl}}+d_{\mathrm{cl}}+U_{\mathrm{cl}}+q_{\mathrm{cl}}$.

\begin{lemma}[An ordinary clipped root]\label{lem:floor-clipped-root}
For a root $i\in I$, define
$\sigma_i=\max(u_i,u_j)+\max(u_i,u_l)$, where
$I=\{i,j,l\}$.  Its root test is equivalent to
\begin{equation}
 d_{\mathrm{cl}}\ge\alpha_i^{\mathrm{cl}}+\sigma_i,\qquad
 d_{\mathrm{cl}}\ge q_{\mathrm{cl}}+\sigma_i,\qquad
 2d_{\mathrm{cl}}\ge P_{\mathrm{cl}}+u_i+\sigma_i.
 \tag{46}\label{eq:clippedcenter}
\end{equation}
\end{lemma}
\begin{proof}
The $j$th term of the root maximum is
\[
 \max(0,b_j-\alpha_i^{\mathrm{cl}},b_i-\alpha_j^{\mathrm{cl}})
       =\alpha_l^{\mathrm{cl}}+\max(u_i,u_j).
\]
It is positive.  The analogous $l$th term contributes
$\alpha_j^{\mathrm{cl}}+\max(u_i,u_l)$.
After subtracting these two terms from the root budget
$P_{\mathrm{cl}}+d_{\mathrm{cl}}-2\alpha_i^{\mathrm{cl}}$,
the root test is
\[
 \max\{0,q_{\mathrm{cl}}-\alpha_i^{\mathrm{cl}},
             P_{\mathrm{cl}}-\alpha_i^{\mathrm{cl}}+u_i-d_{\mathrm{cl}}\}
       \le d_{\mathrm{cl}}-\alpha_i^{\mathrm{cl}}-\sigma_i.
\]
Requiring each of its three branches to be at most the right side gives
exactly the three inequalities in \eqref{eq:clippedcenter}.
\end{proof}

We may lower $q_{\mathrm{cl}}$ to $c$, and redistribute the private
lows to make $\alpha_i^{\mathrm{cl}}=c$, keeping $P_{\mathrm{cl}}$
fixed.  This is possible exactly when $P_{\mathrm{cl}}\ge3c$;
the other two lows can be $c$ and $P_{\mathrm{cl}}-2c$.
Every corresponding high remains at least $2c+u_j$, which is also
greater than $gB_j^{\mathrm f}$, so neither its floor nor its ordinary
high threshold is lost.  The root inequalities only become weaker.  For fixed surplus
vector $x$, put
\[
 \nu_{\mathrm{cl}}=\rho_{\mathrm{cl}}+X_x-m_x,
 \qquad \omega_i=u_i+\sigma_i.
\]
Combining the three lower bounds on $d_{\mathrm{cl}}$ with its upper
bound $P_{\mathrm{cl}}+\nu_{\mathrm{cl}}$ shows that the least choices are
\begin{align}
 P_{\mathrm{cl},i}(x)
    &=\max\{3c,c+\sigma_i-\nu_{\mathrm{cl}},
                                      \omega_i-2\nu_{\mathrm{cl}}\},\nonumber\\
 d_{\mathrm{cl},i}(x)
    &=\max\{c+\sigma_i,(P_{\mathrm{cl},i}(x)+\omega_i)/2\}.
 \tag{47}\label{eq:clippedmin}
\end{align}
For example, the last term in the first maximum is exactly the
condition $(P_{\mathrm{cl}}+\omega_i)/2\le
P_{\mathrm{cl}}+\nu_{\mathrm{cl}}$.  Both the objective and the least
admissible $d_{\mathrm{cl}}$ increase with $P_{\mathrm{cl}}$, proving
the asserted minimality.

Here all full-cone rows can be checked without an omitted membership
test.  The four complementary pair sums are
$d_{\mathrm{cl}}+q_{\mathrm{cl}}$ and $P_{\mathrm{cl}}+u_i$;
the two parity totals are $P_{\mathrm{cl}}+d_{\mathrm{cl}}$ and
$2P_{\mathrm{cl}}+U_{\mathrm{cl}}+q_{\mathrm{cl}}$.
Accordingly the majority and parity rows are equivalent to
\[
 d_{\mathrm{cl}}\ge\max_i u_i,\quad q_{\mathrm{cl}}\le P_{\mathrm{cl}},
 \quad 2d_{\mathrm{cl}}\ge U_{\mathrm{cl}}+q_{\mathrm{cl}},
 \quad d_{\mathrm{cl}}\le P_{\mathrm{cl}}+U_{\mathrm{cl}}+q_{\mathrm{cl}}.
\]
The first follows from $d_{\mathrm{cl}}\ge c+\sigma_i$.
The second follows from $q_{\mathrm{cl}}=c$ and $P_{\mathrm{cl}}\ge3c$.
For the third use $\omega_i\ge U_{\mathrm{cl}}$ and
$2d_{\mathrm{cl}}\ge P_{\mathrm{cl}}+\omega_i$.
For the fourth use the upper gap bound and
\[
 \nu_{\mathrm{cl}}\le\rho_{\mathrm{cl}}+X_x
       <J_{\mathrm{cl}}+X_x=U_{\mathrm{cl}},
 \qquad J_{\mathrm{cl}}-\rho_{\mathrm{cl}}
           =g\left(\sum_{i\in I}B_i^{\mathrm f}+\sum_iA_i^{\mathrm f}\right)>0.
\]
These checks also justify lowering $q_{\mathrm{cl}}$ to $c$: the last
inequality remains valid even with $q_{\mathrm{cl}}=0$.

An admitted root at $k$ cannot improve the ordinary-root minimum.
Indeed put $L_{\mathrm{cl}}=P_{\mathrm{cl}}-d_{\mathrm{cl}}\ge0$.
Its root test implies
\[
 \sum_{i\in I}\max(q_{\mathrm{cl}},L_{\mathrm{cl}}+u_i)
                                   \le P_{\mathrm{cl}}+L_{\mathrm{cl}},
\]
because its actual left side is the sum of the positive parts of
$\max(q_{\mathrm{cl}},L_{\mathrm{cl}}+u_i)-\alpha_i^{\mathrm{cl}}$.
Selecting all three $L_{\mathrm{cl}}+u_i$ branches gives
$2d_{\mathrm{cl}}\ge P_{\mathrm{cl}}+U_{\mathrm{cl}}$.
Selecting $q_{\mathrm{cl}}$ at an index $i$ minimizing $u_i$, and the
other two branches elsewhere, gives
$d_{\mathrm{cl}}\ge q_{\mathrm{cl}}+U_{\mathrm{cl}}-u_i$.
For this $i$, $\sigma_i=U_{\mathrm{cl}}-u_i$ and
$\omega_i=U_{\mathrm{cl}}$.  Thus, after the same reallocation to
$q_{\mathrm{cl}}=\alpha_i^{\mathrm{cl}}=c$, these are exactly the
ordinary-root bounds.  All pair demands and full-cone rows remain valid,
and the objective weakly decreases.

\subsection{Why the clipped optimum has no surplus}
First let $\eta_{\min}=\min_i x_i$ and replace all three $x_i$ by $x_i-\eta_{\min}$.
For a fixed ordinary root the quantities
$\nu_{\mathrm{cl}},\sigma_i,\omega_i$ decrease respectively by
$2\eta_{\min},2\eta_{\min},3\eta_{\min}$.
In \eqref{eq:clippedmin} the middle bound on $P_{\mathrm{cl},i}$ is
unchanged and the last increases by $\eta_{\min}$, so
$P'_{\mathrm{cl},i}\le P_{\mathrm{cl},i}+\eta_{\min}$.
Both lower bounds defining $d'_{\mathrm{cl},i}$ decrease by at least
$\eta_{\min}$, so $d'_{\mathrm{cl},i}\le d_{\mathrm{cl},i}-\eta_{\min}$.
Since $U'_{\mathrm{cl}}=U_{\mathrm{cl}}-3\eta_{\min}$, the total drops by
at least $\eta_{\min}$.  It suffices therefore to consider $\min_i x_i=0$.

For a fixed vector $u$, choose a root minimizing $u_i$.
Sorting the three $u_i$ shows that this choice minimizes both
$\sigma_i$ and $\omega_i$; its values are
$\sigma_i=U_{\mathrm{cl}}-u_{\min}$ and
$\omega_i=U_{\mathrm{cl}}$, where $u_{\min}=\min_i u_i$.
It therefore also minimizes \eqref{eq:clippedmin}.
In these terms
\begin{align*}
 P_{\mathrm{cl}}(x)=\max\{&3c,
 c+J_{\mathrm{cl}}-u_{\min}-\rho_{\mathrm{cl}}+m_x,
 J_{\mathrm{cl}}-2\rho_{\mathrm{cl}}-X_x+2m_x\},\\
 d_{\mathrm{cl}}(x)=\max\{&c+J_{\mathrm{cl}}+X_x-u_{\min},
                    (P_{\mathrm{cl}}(x)+J_{\mathrm{cl}}+X_x)/2\}.
\end{align*}
Now $X_x\le2m_x$ because one slack is zero, while $X_x\ge m_x$ and
$u_{\min}\le s_{\mathrm{cl}}+m_x$.  These three inequalities give
\[
 P_{\mathrm{cl}}(x)\ge P_0^{\mathrm{cl}}
      :=\max\{3c,c+J_{\mathrm{cl}}-s_{\mathrm{cl}}-\rho_{\mathrm{cl}},
                          J_{\mathrm{cl}}-2\rho_{\mathrm{cl}}\},
\]
\[
 d_{\mathrm{cl}}(x)\ge d_0^{\mathrm{cl}}
      :=\max\{c+J_{\mathrm{cl}}-s_{\mathrm{cl}},
                                      (P_0^{\mathrm{cl}}+J_{\mathrm{cl}})/2\}.
\]
Thus every such table has total at least
$3P_0^{\mathrm{cl}}+d_0^{\mathrm{cl}}+J_{\mathrm{cl}}+c+X_x$.
The choice $x=0$ attains the bound without the last term.  This proves
optimality of zero surplus, rather than merely exhibiting a convenient
witness.

Distributing the two choices in $d_0^{\mathrm{cl}}$ over the three in
$P_0^{\mathrm{cl}}$ produces six affine expressions.  Four are exactly
those in \eqref{eq:floorC}.  Write its first two expressions as
$R_1=c+5J_{\mathrm{cl}}-7\rho_{\mathrm{cl}}$ and
$R_2=5c+5J_{\mathrm{cl}}-4s_{\mathrm{cl}}-3\rho_{\mathrm{cl}}$.
The other two expressions are
\[
 \frac{9c+10J_{\mathrm{cl}}-7s_{\mathrm{cl}}-7\rho_{\mathrm{cl}}}{2}
       =\frac{7R_2+R_1}{8},\qquad
 2c+5J_{\mathrm{cl}}-s_{\mathrm{cl}}-6\rho_{\mathrm{cl}}
       =\frac{R_2+3R_1}{4}.
\]
They are convex combinations of retained terms and cannot affect the
maximum.  This proves \eqref{eq:floorC}.

\begin{lemma}[A clipped attainer with exact gap]
\label{lem:floor-exact-clipped}
Every feasible clipped alternative has a rational table of its stated
total, minimum exactly $c$, and gap exactly $g$.
\end{lemma}
\begin{proof}
Choose $i\in I$ minimizing $t_i^{\mathrm{cl}}$.
Set $\alpha_i^{\mathrm{cl}}=c$, one other private low to $c$, and
the third to $P_0^{\mathrm{cl}}-2c$.  Set
\[
 a_k=d_0^{\mathrm{cl}},\qquad b_k=c,\qquad
 b_j=P_0^{\mathrm{cl}}-\alpha_j^{\mathrm{cl}}+t_j^{\mathrm{cl}}
                       \quad(j\in I).
\]
The root and full-cone calculations above apply with $x=0$.
The bound $d_0^{\mathrm{cl}}\le P_0^{\mathrm{cl}}+\rho_{\mathrm{cl}}$
follows directly from the last two terms defining $P_0^{\mathrm{cl}}$.
It proves all ordinary pair level inequalities.  Every entry is at least
$c$, and several equal $c$.

For a face involving $k$ and $j\in I$, the other two lows have sum
$P_0^{\mathrm{cl}}-\alpha_j^{\mathrm{cl}}$.
Its ordinary shortened numerator is exactly $t_j^{\mathrm{cl}}$,
so its shortened radius is $g$.  The paired numerator is
$t_j^{\mathrm{cl}}+c\le t_j^{\mathrm{cl}}+gB_k^{\mathrm f}$,
and the other shortened numerator is at most $c-2c\le0$.
That face distance is exactly $g$.  The other faces have distance at
least $g$ by their level inequalities.  The minimum face distance is
therefore exactly $g$.  The admitted-root sufficiency result supplies
the width-two realization.
\end{proof}

The five closed cases per orientation exhaust \eqref{eq:level}.
The unclipped construction and Lemma~\ref{lem:floor-exact-unclipped},
together with the clipped construction and
Lemma~\ref{lem:floor-exact-clipped}, prove Theorem~\ref{thm:floor}.
For $g=0$, eight entries each at least $c$ give the lower bound $8c$;
the constant table $c$ attains it and has zero gap.

\paragraph{A nonuniform clipped example.}
Take $g=1$, $c=0$, $\tau_0=10$ and all other scales one. In orientation
$\varepsilon=0$, clip high index $k=0$. Then
$t_i^{\mathrm{cl}}=3$, $J_{\mathrm{cl}}=9$, $s_{\mathrm{cl}}=3$ and
$\rho_{\mathrm{cl}}=-7$. The zero-surplus formulas give
$P_0^{\mathrm{cl}}=23$, $d_0^{\mathrm{cl}}=16$, and total $94$.
Choose the private lows as $(a_1,a_2,a_3)=(0,0,23)$. The resulting
lexicographic table is
\[
 (16,3,26,0,26,0,23,0).
\]
At root $a_1=0$ the three maxima are $10,26,3$, summing to its budget
$39$. On the face with highs $b_0,b_1$, the tight shortened radius is
$(26-23)/(1+1+1)=1$. The other level inequalities hold by the construction.
This illustrates a negative signed parameter and an attained clipped
alternative; the global formula still compares it with the other nine
alternatives. At these parameters the global minimum is $31$, attained
by $\mathsf C_{1,3}$; the displayed value $94$ is a different clipped alternative.

\section{Joint total and peak budgets for parity scales}\label{sec:joint}

Separate capacities do not describe a joint budget: a least-total table
may require more peak than the least-peak table. For scales constant on
each cube parity the joint problem has a particularly simple answer.
Let $\tau_x=\alpha$ on even rows and $\beta$ on odd rows, with
$\alpha,\beta>0$. Put $p=\min(\alpha,\beta)$, $q=\max(\alpha,\beta)$,
$s=p+q$. These are raw scales, not multiplied by the requested gap.

\begin{theorem}[Two Pareto corners; ACAP-06]\label{thm:joint}
Let $g>0$, $c\ge0$ be rational. Define $u=\max(c,3sg/2)$ and
\[
 (S_U,M_U)=(8u+4sg,u+sg).
 \tag{48}\label{eq:jointU}
\]
If $c<qg$ there is one more Pareto-minimal pair,
\[
 (S_C,M_C)=((16p+15q)g+c,(4p+3q)g).
 \tag{49}\label{eq:jointC}
\]
There is a response in $\W$ with gap at least $g$, floor at least $c$,
total at most $\Sigma$ and peak at most $H$ if and only if
\[
 (\Sigma\ge S_U\ \hbox{and }H\ge M_U)
 \quad\hbox{or}\quad
 (c<qg,\ \Sigma\ge S_C\ \hbox{and }H\ge M_C).
 \tag{50}\label{eq:jointfeasible}
\]
Each listed pair is attained with exact gap $g$. At $c\ge qg$ only the
first pair is Pareto-minimal; at $g=0$ the sole minimal pair is $(8c,c)$.
The statement concerns upper budgets, not a classification of every
exactly attained cost pair.
\end{theorem}

\begin{proof}
Work first in either fixed orientation with effective low/high scales
$a=g\alpha$, $b=g\beta$, and put $K=2(a+b)$, $J=2a+b$.
In an unclipped branch set
$A_{\rm sl}=2X-P-3T\ge0$, $B_{\rm sl}=2P+X-\sum U_i\ge0$ and
$L=3T+\sum U_i-2X\ge3K$. Cancellation gives
\[
 S=(8L+7A_{\rm sl}+5B_{\rm sl})/3\ge8K,\qquad
 T+\sum U_i=(5L+4A_{\rm sl}+2B_{\rm sl})/3\ge5K.
\]
Thus $M\ge5K/4$. The six face inequalities give $O-E\ge2K$;
the floor therefore also gives $S\ge8c+2K$ and $M\ge c+K/2$.
These two objective lower bounds are attained together by the flat table
with low value $u=\max(c,3(a+b)/2)$ and high value $u+a+b$.

If the common endpoint $T$ is clipped, the calculation for
\eqref{eq:commonclip} gives $S\ge15J+c$, $M\ge3J$.
If a private endpoint $U_3=z$ is clipped, put $D_{\Sigma}=X_1+X_2$, $x=X_3$.
The three relevant face conditions and one mixed root choice imply
\[
 D_{\Sigma}\le T-J,\quad
 U_1\ge X_2+x-T+K,\quad U_2\ge X_1+x-T+K,
 \quad P+T\ge2K.
\]
Also $2x\ge P+3T-2D_{\Sigma}$, so $x\ge K+J$. Hence
\[
 \begin{split}
 M&\ge K+J,\\
 S&\ge P-T+2D_{\Sigma}+3x+2K+z\\
  &\ge\tfrac52P+\tfrac72T-D_{\Sigma}+2K+z\\
  &\ge\tfrac52(P+T)+J+2K+z\ge7K+J+c.
 \end{split}
\]
Clipping requires $c\le b$. The private bounds dominate the common-clipped
ones, since $7K+J=16a+15b\le15J$ and $K+J=4a+3b\le3J$.
Of the two parity orientations, $a=pg$, $b=qg$ has both smaller private
bounds; the reverse orientation differs by $g(q-p)\ge0$ and has no
larger eligibility range.

For a witness in this preferred orientation choose any $x\in[b,J]$ and
use
\[
 F=(b,c,2K-x,K-x,K+x,x,D,D),\qquad D=K+J.
 \tag{51}\label{eq:jointwitness}
\]
All entries are at least $c$ when $c\le b$, its total is $7K+J+c$,
and its peak is $D$. Its root capacity is an equality: the two nonzero
maxima are $J+x,D-x$, whose sum is the available $K+D-b=J+D$.
Substitution in \eqref{eq:strictdistance} gives gap $g$.
If necessary flip one visible label to put the clipped entry in the
larger-tolerance parity. The flat witness is independent of this choice.

Every source is in one of the five clipping cases, so every feasible
cost pair dominates one of the two constructed pairs. For $c<qg$,
$S_C<S_U$ and $M_C>M_U$; at $c=qg$ the clipped pair has equal total
and larger peak and is dominated. Above it clipping is impossible.
This proves the complete budget statement.
\end{proof}

For uniform scales at zero floor, the two pairs are $(31g,7g)$ and
$(32g,5g)$. In particular there is no continuous Pareto segment between
them, although the underlying costs vary continuously within their
respective attaining families. This is an optimization over a union of
regions, rather than a convex cost set.

\begin{corollary}[Inverse budget formula]\label{cor:inverse}
For $\Sigma\ge8c$, $H\ge c$, define
\[
 g_U=\min\left\{\frac{\Sigma}{16s},\frac{\Sigma-8c}{4s},
                    \frac{2H}{5s},\frac{H-c}{s}\right\},\qquad
 g_C=\min\left\{\frac{\Sigma-c}{16p+15q},\frac{H}{4p+3q}\right\}.
\]
The greatest attainable gap under both budgets and the floor is
$\max(g_U,g_C)$ if $g_C\ge c/q$, and $g_U$ otherwise.
\end{corollary}
\begin{proof}
Solve the two budget inequalities in each case of
Theorem~\ref{thm:joint}. The clipped alternative is eligible only when
its gap reaches $c/q$. The equality-threshold clipped table is dominated,
so including it in the inverse causes no change. Both cases have explicit
attainers. Below the stated budgets even the constant floor is impossible.
\end{proof}

\section{Scope, further extensions, and assurance}\label{sec:scope}

\subsection{Mathematical scope and possible use}
The formulas quantify a specific resource penalty: the error caused by
restricting a width-two response to two independent hidden stars. They
can be applied after exact boundary minimization of a source network.
The weighted distance construction returns a nearest two-star response;
the capacity formulas bound the penalty from observable costs alone.
The accompanying exact routines implement these table-level tasks. Actual
network synthesis is the companion theorem's separate construction.
No empirical speedup for an application is claimed.

There are several explicit boundaries. The source class is $\W$, not the
whole nonnegative orthant. The tolerances are strictly positive. Costs and
budgets are unweighted even when the error is weighted. The floor theorem
is about total cost; it does not solve the arbitrary-eight-scale joint
total/peak/floor problem. The parity joint theorem does not classify all
presentations or all exact cost pairs. A real-valued existence completion
does not give a rational representation for irrational input. The
arbitrary-target bound \eqref{eq:arbitrarytarget} is only an upper estimate.
These are limits of the statements, rather than unresolved steps in their
proofs. Sensitivity, redistribution and global hardest-input stability are
reserved for separate treatment.

\subsection{Verification scope and the supporting record}
The principal evidence is the displayed mathematical arguments, with the
root-capacity and graph realizability results explicitly imported from
\cite{compression}. The exact standard-library checker expands the ten
peak identities coefficient by coefficient, evaluates the new constructor
on rational boundary and interior cases, verifies all listed source-cone
and gap inequalities, and rejects
deliberate alterations. Such finite regressions detect transcription and
implementation errors; they do not establish the universal statements
by themselves. An exact linear-programming oracle, independent of the closed formulas,
also minimizes the costs over the forty root/clipping systems and calculates
distance directly over the six cones. It checks primal and dual certificates,
or infeasibility certificates, using rational arithmetic. In particular a
consistently inflated but attainable peak value is rejected. These tests
strengthen implementation checking; the universal laws have the printed proofs.
The oracle is adapted from the additional reviewer's code and shares its
LP algorithm and partial implementation lineage; agreement between them
is not independent on those axes.

The support supplies the claim-to-premise matrix, readable analytical proof,
verification report, reproduction instructions, bounded novelty audit and
assurance records. The paper and its supporting record share DOI
\href{https://doi.org/10.5281/zenodo.23522843}{10.5281/zenodo.23522843}; the record contains
the manuscript and support archive, with exact source and file identities. Additional Claude reviews and the package-only
fresh-context exposition audit of edition 2 have distinct scopes. The support
records their inputs, prior exposure, shared lineage and editorial carry-forward
to this edition, together with the release-gate decisions.

\subsection{AI assistance, computational resources, and human role}
OpenAI Codex was used to develop arguments, audit dependencies and prior
work, write the exposition and exact code, and assemble the supporting
record. Earlier scoped AI reviews used GPT and Claude systems; the report
identifies their actual inputs and review scopes where recorded. Role
separation and agreement are not treated as independence. Python exact
rational arithmetic is used for the new checks; no floating-point solver
is required by their public routes. The bounded checks ran as single
processes with memory caps recorded in the report. Numerical optimization
used in historical discovery is distinguished from exact checking.

Robert Barritz directs problem selection and release decisions. No human
mathematician has technically examined this work. His non-specialist
project reading is not a mathematical review of this edition. There is
no completed proof-assistant formalization. Claims remain proof-supported
candidates under AIM-R v2.5 \cite{aimr}. Its human-understandability
requirement is a separate release gate: successful computations cannot
waive a missing explanation or a substantiated exposition defect.

Material corrections should be reported to Robert Barritz through the
public research feedback form, \url{https://tally.so/r/XxVr7O}, identifying
the paper edition, claim and supporting evidence. The assurance record
states the correction procedure and response clocks under AIM-R.


\begin{thebibliography}{9}
\bibitem{compression}
R. Barritz, \emph{Sharp compression and rigidity of ternary Boolean costs:
exact nonnegative representations at treewidth two}, edition 7, corrected
published files, 2026. \href{https://doi.org/10.5281/zenodo.23502624}{doi:10.5281/zenodo.23502624}.
AI-assisted candidate results; the named graph premises are retained at
that assurance status.

\bibitem{boros}
E. Boros and A. Gruber, \emph{On quadratization of pseudo-Boolean functions},
2014. \url{https://arxiv.org/abs/1404.6538}.

\bibitem{cohen}
D. A. Cohen, M. C. Cooper and P. G. Jeavons,
\emph{An algebraic characterisation of complexity for valued constraints},
CP 2006, LNCS 4204, 107--121.
\url{https://www.cs.ox.ac.uk/activities/constraints/publications/CP06expressibility.pdf}.

\bibitem{cueto}
M. A. Cueto, J. Morton and B. Sturmfels,
\emph{Geometry of the restricted Boltzmann machine},
Contemporary Mathematics 516 (2010), 135--153.
\url{https://arxiv.org/abs/0908.4425}.

\bibitem{seigal}
A. Seigal and G. Mont\'ufar, \emph{Mixtures and products in two graphical models},
2017.
\url{https://arxiv.org/abs/1709.05276}.

\bibitem{sonthalia}
R. Sonthalia, A. Seigal and G. Mont\'ufar,
\emph{Supermodular rank: set function decomposition and optimization},
2023. \url{https://arxiv.org/abs/2305.14632}.

\bibitem{montufar}
G. Mont\'ufar and J. Morton, \emph{Discrete restricted Boltzmann machines},
Journal of Machine Learning Research 16 (2015), 653--672.
\url{https://jmlr.org/papers/v16/montufar15a.html}.

\bibitem{montufar-rauh-ay}
G. Mont\'ufar, J. Rauh and N. Ay, \emph{Expressive power and approximation
errors of restricted Boltzmann machines}, 2014.
\url{https://arxiv.org/abs/1406.3140}.

\bibitem{aimr}
R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard
(AIM-R)}, v2.5, accepted editorial edition 2, 2026.
\href{https://doi.org/10.5281/zenodo.23485130}{doi:10.5281/zenodo.23485130}.
\end{thebibliography}
\end{document}